\documentclass[11pt]{article}
\usepackage[margin=1.02in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\hypersetup{pdftitle={Edge fluctuations and maximizing curves for Luce increasing subsequences},pdfauthor={Christopher D. Long}}
\title{Edge fluctuations and maximizing curves for Luce increasing subsequences}
\author{Christopher D. Long}
\date{1 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For ordinary Sukhatme weights $n,n-1,\ldots,1$, we identify the
limiting distribution of the longest increasing subsequence. With a
first-order center approximately $3.07154\sqrt n$ (the exact coefficient
is defined by an ordinary differential equation), the fluctuation scale
is $n^{1/6}$. The limit is the maximum of directed-landscape path
length minus an explicit quadratic integral along the path. In unit
action time the coefficient of this penalty is asymptotic to
$12/(1-s)^2$ at the slow endpoint. All fixed absolute moments converge.
The same formula holds for every fixed positive power of the ordinary
weights and every positive nonincreasing $C^1$ rate profile. In the
natural coupling every nonconstant profile in this class has a strictly
smaller limit than the homogeneous Tracy--Widom variable at the
specified center and scale.

For two consecutive constant-rate blocks we identify the fluctuation
law at every pair of rates and positive block proportions. A boundary
optimum gives the GUE law, an interior optimum gives a supremum of
two independent Airy processes, and competing optima give the maximum
of two independent contributions. A critical boundary gives the
Airy$_{2\to1}$ marginal. For any finite nonincreasing step profile,
the law is a directed-landscape variational formula with an explicit
quadratic term at each change of rate. At the profile-dependent center,
every nonincreasing array whose smallest-to-largest rate ratio tends to one has GUE fluctuations at any rate of convergence. We also prove uniqueness of
the maximizing curve for nonincreasing smooth profiles of finite
variational value.
\end{abstract}
\section{The fluctuation questions}
A Luce permutation sorts independent exponential clocks, one for each
label. Its longest increasing subsequence (LIS) can be read in the
sequence of clock values in label order, since ranking the clocks
preserves comparisons and inversion preserves the LIS length.
Chatterjee, Diaconis and Kim ask for the distribution of this statistic
\cite[p.~140]{CDK}. Borga and Dubach discuss its fluctuations in
\cite[\S1.6]{BD}. Deuschel and Zeitouni developed the variational description of limiting curves for iid planar samples \cite{DZ}. First-order shape theorems for regular profiles and
the endpoint profile $f(x)=1-x$ are available in
\cite{BD,Shape}. At equal rates, Baik, Deift and Johansson identify
the GUE Tracy--Widom law and its moments \cite{BaikDeiftJohansson1999}.
We write $\chi_2$ for a random variable with that law.

\paragraph{The ordinary Sukhatme distribution.}
For rates $n,n-1,\ldots,1$, Theorem~\ref{thm:global-lis-law} gives the
limiting law of the full LIS requested on page 140 of \cite{CDK}.
Its random input is the standard directed landscape. A deterministic
penalty, computed from the maximizing clock curve, changes the weight
of a path according to its squared distance from that curve. For
constant rates the penalty vanishes and the classical GUE law returns.
The proof identifies the joint limit of different sparse thinnings of
the same Poisson passage field, then controls optimization all the way
to the terminal clock singularity. The paper also treats the fluctuation
question in \cite[\S1.6]{BD} for fixed positive nonincreasing smooth
profiles. A companion manuscript treats all fixed positive $C^1$
profiles, including competing stable curves and degenerate maxima
\cite[Theorem~1.1 and \S\S19--23]{Regular}.

\paragraph{A full law at a rate step.}
Suppose the first $\lfloor0.9n\rfloor$ labels have rate one and all
remaining labels have rate four. With probability tending to one the
full LIS has exactly the length of the LIS within the first block.
Consequently its center is $2\sqrt{\lfloor0.9n\rfloor}$ and its
fluctuations on the $\lfloor0.9n\rfloor^{1/6}$ scale have law $\chi_2$
in the limit. A smooth strictly increasing profile with two maximizing curves is constructed in Section~\ref{sec:smooth-coexistence}. Theorem~\ref{thm:two-step-tw} specifies the range of
parameters and gives convergence of moments. Theorem~\ref{thm:lis-two-step-gluing} determines the limiting laws throughout the two-rate phase diagram. Sections~\ref{sec:near-flat-tw}
and~\ref{sec:lis-rate-stability} treat small perturbations of rates.
For the analytic array $\lambda_{n,i}=1+c n^{-1/3}(1-i/n)$, centering
by $2\sqrt n$ produces the shifted limit $\chi_2+c/4$ for every fixed
$c>0$ (Proposition~\ref{prop:analytic-tilt}).
Section~\ref{sec:lis-finite-blocks} bounds the
fluctuation scale for any fixed number of constant-rate blocks. Theorem~\ref{thm:lis-several-blocks} identifies the law for all nonincreasing step profiles and whenever the block cuts have a unique nondegenerate interior optimum.

\paragraph{A maximizing curve for the full ordinary array.}
Borga and Dubach ask whether their variational formula has a unique
smooth optimizing curve \cite[\S3.4, after Remark~3.15]{BD}.
We prove this for nonincreasing $C^1$ profiles with summable square roots of rate-band widths, including the positive profiles bounded away from zero, and solve the endpoint problem for $f(x)=1-x$. This last
profile gives ordinary Sukhatme rates $n,n-1,\ldots,1$ up to a common
factor and the grid convention in \cite{Shape}. As the limiting label
fraction approaches one, the optimal rank satisfies
$1-y\sim 2(1-x)/3$. A coupling with iid samples from the limiting permuton costs $O(\log n)$ in every finite moment norm for the ordinary profile. Theorem~\ref{thm:global-scale} gives the exact order $n^{1/6}$ for the standard deviation of the full LIS. Its proof bounds the loss along homogeneous maximizing chains on successively smaller squares near the slow endpoint. The local fluctuation result uses the original
deterministic rows. For terminal depths $h$ through $h+m-1$, it applies
whenever $\sqrt h\ll m\ll h^{7/8}$ in the clock windows specified in
Section~\ref{sec:ordinary-box}. The global optimization over competing paths is carried out in Sections~\ref{sec:scalar-critical-thinning}--\ref{sec:ordinary-distribution}.

\section{Tracy--Widom fluctuations for a fixed two-step profile}
\label{sec:two-step-tw}

Write $L_n$ for the LIS of a Luce permutation with labels in their
original order. In the independent-clock construction,
$X_i\sim{\rm Exp}(\lambda_i)$ and $L_n$ is exactly the longest strictly
increasing subsequence of $(X_1,\ldots,X_n)$. Ranking the clocks
preserves their comparisons, and inversion exchanges the draw-order
and label-to-rank conventions without changing LIS. The sequence of
labels is not reversed here.

Let $H_k$ be the LIS of a uniform permutation on $k$ labels and put
$H_0=0$. Baik, Deift and Johansson \cite{BaikDeiftJohansson1999} proved
convergence in law of $(H_k-2\sqrt k)/k^{1/6}$ to the GUE Tracy--Widom
variable $\chi_2$ and convergence of its moments. In particular, for
each finite $p\ge1$,
\begin{equation}\label{eq:two-step-bdj}
 \|H_k-2\sqrt k\|_p\le C_p(1+k)^{1/6}.
\end{equation}
The boundary comparison below uses this one-point estimate.

\begin{theorem}[Two constant positive rates in the boundary regime]
\label{thm:two-step-tw}
Fix $a>0$, $r>2$, and $0<\alpha<1$. Give the first
$m=\lfloor\alpha n\rfloor$ labels rate $a$ and the rest rate $ra$.
Define
\[
 h_r=\left(1-\frac1{(r-1)^2}\right)^{(r-2)/2}
             \left(1+\frac1{r-1}\right).
\]
Suppose $\sqrt{\alpha}>h_r\sqrt{1-\alpha}$; in particular,
$\alpha>4/5$ suffices for every $r>2$. Let $H_m^{(1)}$ be the LIS of
the first block in the same realization. For every finite $p\ge1$,
\[
 \|L_n-H_m^{(1)}\|_p=o(n^{1/6}),\qquad
 \frac{L_n-2\sqrt m}{m^{1/6}}\ \Longrightarrow\ \chi_2
\]
with convergence of all moments. Thus the version centered by
$\mathbb E L_n$ has limit $\chi_2-\mathbb E\chi_2$ at the same scale,
and $\operatorname{Var}(L_n)/m^{1/3}\to\operatorname{Var}(\chi_2)$.
If $r>3$, then $\mathbb P(L_n=H_m^{(1)})\to1$.
\end{theorem}

\begin{proof}
For $0\le x\le1$, put $y=-a^{-1}\log x$, with $y=+\infty$ at
$x=0$. Let $A_n(x)$ be the first-block LIS restricted to clocks at
most $y$, and $B_n(x)$ the second-block LIS restricted to clocks
strictly greater than $y$. Splitting a chain between the label blocks,
and conversely concatenating chains, gives the exact identity
\[
 L_n=\max_{0\le x\le1}\{A_n(x)+B_n(x)\}.
\]
At $x=0$ the sum is $H_m^{(1)}$, and at $x=1$ it is the LIS of the
entire second block. Let $N_1(x)$ and $N_2(x)$ be the two retained
counts. Their means are $m(1-x)$ and $(n-m)x^r$, respectively.

For any fixed $\epsilon,D>0$, outside an event of probability
$O_{\epsilon,D}(n^{-D})$, simultaneously for all $x$,
\begin{equation}\label{eq:two-step-uniform}
 \left|A_n(x)-2\sqrt{m(1-x)}\right|
 +\left|B_n(x)-2\sqrt{(n-m)x^r}\right|
       \le C_{\epsilon,D}n^{1/6+\epsilon}.
\end{equation}
To see the uniformity, consider all deterministic counts
$k=0,\ldots,m$ of the smallest first-block clocks, and the analogous
$k$ largest second-block clocks. For each $k$ the order induced on the
selected rows is a uniform permutation of size $k$, since within a
block the clocks are iid and continuous. A union bound over at most
$2(n+1)$ choices and \eqref{eq:two-step-bdj}, with a fixed even moment
$p>(D+2)/\epsilon$, gives the stated deviations from $2\sqrt{k}$.
For the counts, if $U_1,\ldots,U_M$ are iid uniform and $N(v)$ counts
$U_i\le v$, then
\[
 \sup_{0\le v\le1}\left|\sqrt{N(v)}-\sqrt{Mv}\right|
               \le C_D\sqrt{\log n}
\]
with probability $1-O_D(n^{-D})$ for $M\le n$, $n\ge2$.
At $v=j/M$ the binomial Bernstein bound yields
$|N(v)-j|\le C(\sqrt{j s}+s)$ with failure probability at most
$2e^{-s}$. For $j\le s$ this bounds both square roots by $C'\sqrt s$;
for $j>s$ divide by $\sqrt j$. Interpolate between consecutive grid
points using monotonicity and take $s=(D+3)\log n$.
The same bound holds with a strict threshold, by one-sided limits.
Applying the probability integral transform separately in the two
blocks gives \eqref{eq:two-step-uniform}, without replacing the
permutation ranks by independent quantiles.

The function $x^{r/2-1}(1+\sqrt{1-x})$ has maximum $h_r$ on $[0,1]$.
Indeed, setting $z=\sqrt{1-x}$ reduces it to
$(1-z)^{(r-2)/2}(1+z)^{r/2}$, which is maximized at
$z=1/(r-1)$. The strict hypothesis and $m/n\to\alpha$ therefore give
a constant $c>0$ such that for all $x\in[0,1]$ and all large $n$,
\begin{equation}\label{eq:two-step-gap}
 2\sqrt m-2\sqrt{m(1-x)}-2\sqrt{(n-m)x^r}
                             \ge c\sqrt n\,x .
\end{equation}
Here $1-\sqrt{1-x}=x/(1+\sqrt{1-x})$ and $1+\sqrt{1-x}\le2$.
Thus $x=0$ is the unique maximizing threshold for the deterministic
shape. Since $h_r<2$, the simpler condition in the statement suffices.

Choose $2/(3r)<d<1/3$, set $x_n=n^{-d}$, and take
$\epsilon<1/3-d$. At every $x\ge x_n$ the gap in
\eqref{eq:two-step-gap} dominates the errors in
\eqref{eq:two-step-uniform} there and at $x=0$. Hence outside the
exceptional event every optimizer lies below $x_n$, and
\[
 0\le L_n-H_m^{(1)}\le B_n(x_n)
\]
by monotonicity of $B_n$ and $A_n(x)\le H_m^{(1)}$. Conditional on
$N_2(x_n)=k$, $B_n(x_n)$ has law $H_k$.
The binomial moment bound
$\|N_2(x_n)\|_p\le C_p(1+n x_n^r)$ follows for integer $p$ by expanding
in falling factorials, and extends to smaller exponents. Thus by
\eqref{eq:two-step-bdj},
$\|B_n(x_n)\|_p\le C_p(1+\sqrt{n x_n^r})=o(n^{1/6})$.
On the exceptional event use the deterministic upper bound $n$ and
choose $D>2p$. This proves the $L^p$ approximation. The homogeneous
limit, its moments, and the exact-mean version now transfer from
$H_m^{(1)}$. For $r>3$ one may also choose $d>1/r$; then
$\mathbb P(N_2(x_n)>0)\le nx_n^r=o(1)$.
\end{proof}

The rate profile in Theorem~\ref{thm:two-step-tw} is positive and
bounded with one fixed interior jump. Its maximizing threshold is at
the boundary of the split problem. Neither structural feature is among
the hypotheses of the conjecture for a smooth positive profile with
a nondegenerate interior maximizing path. The phase condition above
also has a shape interpretation: \eqref{eq:two-step-uniform} yields
\[
 \frac{L_n}{2\sqrt n}\ \longrightarrow\
 \max_{0\le x\le1}
   \left(\sqrt{\alpha(1-x)}+\sqrt{1-\alpha}\,x^{r/2}\right)
\]
in probability for any fixed $\alpha$ and $r>0$. For $r>2$, equality
$\sqrt{\alpha}=h_r\sqrt{1-\alpha}$ gives both a boundary and an interior
shape maximizer. The limiting law at this transition, together with the
interior and borderline cases, follows from the joint passage estimates
in the next section.

\section{The fluctuation law throughout the two-step phase diagram}
\label{sec:lis-two-step-gluing}

The first $\lfloor pn\rfloor$ rows have rate $a$, and the remaining
rows have rate $ra$, where $0<p<1$ and $r,a>0$ are fixed. For the cut
coordinate $x=e^{-at}$ define $p_1=p$, $p_2=1-p$,
$q_1(x)=1-x$ and $q_2(x)=x^r$. Put
\[
 S(x)=2\sum_{i=1}^2\sqrt{p_iq_i(x)},\quad S_*=\max_{[0,1]}S .
\]
All limits below use the common normalization
$Z_n=(L_n-\sqrt n S_*)/n^{1/6}$. Independent copies of the stationary
Airy$_2$ process are denoted by $\mathcal A_1,\mathcal A_2$. Each
one-point marginal is GUE Tracy--Widom. The subscripts index independent
copies, not different Airy ensembles.

If $x_*\in(0,1)$ is a maximizing cut, define
\[
 d_i=(p_iq_i(x_*))^{1/6},\qquad
 c_i=\frac{d_iq_i'(x_*)}{2q_i(x_*)},
\]
and
\[
 V_*=\sup_{z\in\mathbb R}
 \left\{\sum_{i=1}^2 d_i\mathcal A_i(c_i z)
                  +\tfrac12 S''(x_*) z^2\right\}.
\]
\begin{theorem}\label{thm:lis-two-step-gluing}
The following limits hold in distribution and with convergence of every
finite absolute moment.
\begin{enumerate}
\item If $S$ has a unique interior maximum, then $Z_n\Rightarrow V_*$.
\item If $S$ is maximized both at $0$ and at an interior point $x_*$,
then $Z_n\Rightarrow \max\{p^{1/6}\chi_2,V_*\}$, where $\chi_2$ is
independent of both Airy processes.
\item If $0$ is the unique maximizing cut and $S'(0+)<0$, then
$Z_n\Rightarrow p^{1/6}\chi_2$.
\item At $r=2,\ p=4/5$ one has
\[
 Z_n\ \Longrightarrow\ p^{1/6}\sup_{s\ge0}
                \{\mathcal A_1(s)-s^2\}.
\]
The half-line supremum has the one-point Airy$_{2\to1}$ law at parameter
zero by Quastel and Remenik \cite{QR}.
\end{enumerate}
These limits also hold for iid samples of size $n$ from the corresponding
two-step Luce permuton.
\end{theorem}

For $r<2$ there is always one interior maximum. For $r=2$ it is
interior when $p<4/5$, and the strict boundary case occurs when $p>4/5$.
For $r>2$ define
\[
 h_r=\left(1-\frac1{(r-1)^2}\right)^{(r-2)/2}
        \left(1+\frac1{r-1}\right).
\]
The interior, coexistence and strict boundary cases occur, respectively,
when $\sqrt{p/(1-p)}$ is less than, equal to, or greater than $h_r$.
Indeed $S'(x)=0$ is equivalent to
$r x^{r/2-1}\sqrt{1-x}=\sqrt{p/(1-p)}$. Its left side is strictly
decreasing for $r\le2$ and has one strict interior maximum for $r>2$.
In the latter case the larger root, when it exists, is a strict local
maximum of $S$. Equality of its value and $S(0)$ occurs precisely at
the maximum of $x^{r/2-1}(1+\sqrt{1-x})$, namely $h_r$. A double root
of $S'$ is not a local maximum. In particular any interior maximizing
point has $S''(x_*)<0$, and $x=1$ is never optimal.

\begin{proof}
\textit{Reduction to homogeneous Poisson rectangles.}
In a homogeneous block, adding independent uniform first coordinates
and sorting by them preserves the joint law of all cut-restricted
subsequence lengths. Applying the block clock CDF to the heights gives
a uniform planar point sample in the unit square. In the second block
reflect both coordinates, making its above-cut LIS a below-cut LIS
of height $q_2(x)$. In the first block the height is $q_1(x)$.
Reflection of both coordinates preserves the chain length. Write
$H_i(x)$ for these two independent processes. Splitting and concatenating
chains gives $L_n=\max_x(H_1(x)+H_2(x))$. Strict and weak cut conventions
can be matched before reflection. At a point-clock equality the corresponding
alternative convention changes the score by at most one, uniformly in
$x$, because all heights are distinct almost surely.

We first use independent Poisson samples in the two squares with
intensities
\[
 k_i=p_i n+O(\sqrt n\log n).
\]
The fixed-count result follows by sandwiching all cuts simultaneously.
Sample iid points sequentially within each block and use Poisson counts
with means $\lfloor p_i n\rfloor\pm 2\sqrt n\log n$ for the lower and
upper experiments (an $O(1)$ floor change is immaterial). A Chernoff
bound shows the actual block count lies between its two Poisson
comparators outside an event of probability $O_D(n^{-D})$ for every
$D$. The same is true for the binomial pair of counts in an iid
two-step permuton sample. Counts for the two blocks of each Poisson
experiment can be taken independent, and the iid streams independent
of all counts. In each sandwich the positions and hence all chain
comparisons are nested. Changing the intensity as above shifts the
deterministic center of either block by at most $O(\log n)$, uniformly
in the cut. Consequently the two bounding scalar limits will coincide.

\textit{Homogeneous endpoint estimates.}
Let $H_k(q)$ be the below-height-$q$ length for an intensity-$k$
Poisson cloud in the unit square. For $q_0>0$ put $t=\sqrt{kq_0}$.
Transposition and rescaling the two coordinates send this process to
unit intensity in a rectangle with endpoint
$(tq/q_0,t)$ and origin $(0,0)$. Write $L(u,v)$ for that homogeneous
passage length. For fixed compact sets of $s$,
\[
 \frac{L(t+2t^{2/3}s,t)-2\sqrt{t(t+2t^{2/3}s)}}{t^{1/3}}
          \ \Longrightarrow\ \mathcal A_1(s)
\]
in the topology of uniform convergence to a continuous limit. Moreover,
for any $R<\infty$ there are $c_R,C_R>0$ such that, for all sufficiently
large $t$ and all $u\ge0$,
\begin{equation}\label{eq:lis-airy-box-tail}
 \mathbb P\left(\sup_{|s|\le R}
  \frac{|L(t+2t^{2/3}s,t)-2\sqrt{t(t+2t^{2/3}s)}|}{t^{1/3}}>u\right)
       \le C_R e^{-c_R u}.
\end{equation}
The normalization is the one in
Cator and Pimentel \cite[(1.1) and Theorem~1]{CP}.
Both conclusions for arbitrary real $t\to\infty$, and the uniform
supremum-tail bound, follow from
Dauvergne and Vir\'ag \cite[Corollary~13.6 and Theorem~13.8(3)]{DV}. Their horizontal and
height units are $2t^{2/3}$ and $t^{1/3}$. Centering by the exact
square-root shape instead of its tangent subtracts
$-s^2+O_R(t^{-1/3})$ in height units. For the box bound, apply (13.7)
to the compact set of start $(0,0)$ and endpoints $(s,1)$,
$|s|\le R$. Its exponential bound on the positive supremum and
cubic exponential bound on the negative supremum imply
\eqref{eq:lis-airy-box-tail}.

Here are two coarser estimates also used at the endpoints. Outside
a set of probability $O_D(n^{-D})$, uniformly over $0\le q\le b\le1$
for a fixed deterministic $b$ and $k\asymp n$,
\begin{equation}\label{eq:lis-glue-coarse}
 |H_k(q)-2\sqrt{kq}|
  \le C_{\eta,D}\big((1+kb+\log n)^{1/6} n^\eta+\sqrt{\log n}\big)
\end{equation}
for any fixed $\eta>0$. Indeed the retained Poisson count $N(q)$,
uniformly on a mesh of heights with spacing $1/k$ and then by
monotonicity between adjacent heights, satisfies
$|\sqrt{N(q)}-\sqrt{kq}|\le C_D\sqrt{\log n}$. This follows from the
Poisson Bernstein inequality at each mesh point, also inserting the
point $b$. The total count is $O(n)$ off a superpolynomially small
event and $N(b)\le C_D(1+kb+\log n)$. Conditional on the total count,
the first coordinates of the $j$ points with smallest heights are in
uniform relative order for each deterministic $j$. The uniform
permutation moment bound
$\|H_j-2\sqrt j\|_s\le C_s(1+j)^{1/6}$ of
\href{https://arxiv.org/abs/math/9810105}{Baik--Deift--Johansson,
Theorem~1.2}, followed by a union bound over $j\le Cn$ with $s$ large,
gives \eqref{eq:lis-glue-coarse}. All polynomially small exceptional
sets below may have arbitrarily large fixed exponents. The total
Poisson count has $L^s$ norm $O_s(n)$, so their contributions can also
be discarded in any specified finite moment.

\textit{Interior cuts.}
Set $x=x_*+n^{-1/6}z$. In block $i$ the spatial parameter in the
preceding homogeneous theorem is
$t^{1/3}(q_i(x)/q_i(x_*)-1)/2\to c_i z$ and the height multiplier
$t^{1/3}/n^{1/6}\to d_i$, uniformly on compact $z$-intervals.
Subtracting the exact two block shapes, using independence and adding
back the second-order Taylor expansion of $S$ gives process convergence
on every compact interval to the process in $V_*$. The $O(\log n)$
error from the sandwich intensities is negligible uniformly.

To justify the unrestricted maximum, choose a small fixed neighborhood
of $x_*$ with $S_*-S(x)\ge c|x-x_*|^2$ throughout. In any unit interval
$j\le z\le j+1$ in this neighborhood, apply the homogeneous
box estimate separately at its own reference height
$q_i(x_*+j n^{-1/6})$. Both heights are bounded away from zero. Their
derivatives are bounded, so the entire interval is covered by one
homogeneous box of fixed size. Constants are uniform in $j$ and $n$,
since every rescaled $t$ tends uniformly to infinity. Thus, for
$|j|\ge2$, the probability that the maximum on this interval exceeds
$\sqrt n S_*+u n^{1/6}$ is at most
$C\exp[-c(u+j^2)]$ for $u\ge0$, with an adjusted constant to cover
the intensity errors. For a lower comparison value
$\sqrt n S_*-B n^{1/6}$ the bound is $C\exp[-c(j^2-B)]$
when $c'j^2\ge 2B$, after adjusting constants. The score at the
reference cut is tight by the homogeneous theorem. First fixing $B$
and then sending the cut radius to infinity localizes the local
optimizer; the empirical score at a cut outside fixed neighborhoods
of all shape maximizers has an order-$\sqrt n$ deficit by
\eqref{eq:lis-glue-coarse} with $b=1$. The union bound on the upper
tails also gives all fixed moments for the normalized local maximum,
while its lower tail is bounded at the reference cut. This proves the
interior assertion and the limit and uniform integrability of the
interior contribution in the coexistence case.

\textit{The boundary.}
Only $r\ge2$ can give a boundary maximum. In a fixed sufficiently
small one-sided neighborhood of zero the gap is at least $c x$ if
$S'(0+)<0$, or at least $c x^2$ at $r=2,\ p=4/5$.
Set $\eta=1/100$. The coarse estimate with $b=1$, applied also at
$x=0$, shows that the neighborhood maximum is attained with
$x\le n^{-1/3+2\eta}$ in the former case and
$x\le n^{-1/6+\eta}$ in the latter, up to the polynomial errors
already described. In both cases throughout this window
$k_2 q_2(x)\le C n^{2/3+2\eta}$.
Applying \eqref{eq:lis-glue-coarse} on this smaller second-block
height range shows its centered error is $o(n^{1/6})$ in every fixed
$L^s$, uniformly in the window: the exponent
$(2/3+2\eta)/6+\eta$ is smaller than $1/6$.

In the linear-gap case the window has size $o(n^{-1/6})$. The first
block's shape-centered process differs there from its value at zero
by $o_{\mathbb P}(n^{1/6})$ by compact process convergence and
continuity. The bound \eqref{eq:lis-airy-box-tail} makes the
approximation valid in every finite $L^s$. The sum of the deterministic
shapes is at most its value at zero up to $O(\log n)$, and zero itself
is admissible. The boundary maximum is therefore $H_1(0)+o_{L^s}(n^{1/6})$.

In the quadratic case set $x=n^{-1/6}z$ with $z\ge0$. On compacts
the limit process is
\[
 p^{1/6}\mathcal A_1(-p^{1/6}z/2)-\sqrt p\,z^2/4 .
\]
In fact $q_2(x)=x^2$ makes its shape exactly linear, canceling the
linear first-block term, and its centered fluctuations were bounded
above. The quadratic gap and \eqref{eq:lis-airy-box-tail} in unit
$z$-intervals for the first block alone now yield the same localization
and moment bounds as for the interior. The second-block uniform error
on the window tends to zero in all fixed norms after rescaling.
Substitution $s=-p^{1/6}z/2$ gives the stated half-line supremum
by time reversal of the stationary Airy$_2$ process.

\textit{Independence at coexistence.}
The endpoint $q_1(0)=1$ and the interior endpoint $q_1(x_*)<1$ are
on distinct macroscopic rays in the same first-block Poisson square.
We show the boundary value and the compact interior process are
asymptotically independent. For any finite collection of the interior
cut coordinates $z$, write the corresponding unit-square endpoints
as $v=(1,q_1(x_*+n^{-1/6}z))$ and also include $v=(1,1)$.
For a fixed $0<e<1$ split the passage to each $v$ at $e v$.
Let $X_v,Y_v,I_v$ denote the full, suffix, and initial passage
values, respectively centered by their exact rectangular shapes and
divided by $n^{1/6}$. The respective unscaled shapes are $2t$,
$2(1-e)t$, and $2et$, $t=\sqrt{k_1 v_2}$. Almost surely the deterministic
split points contain no Poisson points. Superadditivity gives
$X_v-Y_v\ge I_v$. Hence
\[
 \mathbb E |X_v-Y_v|
 \le |\mathbb E X_v-\mathbb E Y_v|+2\mathbb E|I_v|.
\]
The homogeneous one-point convergence and moment bounds, applied at
$t,(1-e)t,et$, give, along each such endpoint sequence,
$\limsup_n\mathbb E |X_v-Y_v|\le
 C[1-(1-e)^{1/3}+e^{1/3}]$.

For each fixed $e$, restrict each suffix from $ev$ to $v$ to a fixed
narrow tube about its limiting line segment. One union of tubes
contains all the interior suffixes, and a disjoint tube contains the
boundary suffix, since their limiting rays are distinct and their
horizontal coordinate is at least $e$. Restricting changes no suffix
value with probability tending to one. Indeed a passage leaving the
tube has to meet a fixed compact set separated from the straight
segment. The sum of the shapes before and after any such point is
strictly smaller than the endpoint shape by the strict
Cauchy--Schwarz inequality, uniformly by compactness. Approximate
the crossing point by a fixed fine rectangular mesh, enlarging both
rectangles to bound both passage values from above. Uniform continuity
preserves the gap. The homogeneous one-point law of large numbers on
the finitely many mesh rectangles and on the full suffix proves the
claim, also for the moving endpoints by deterministic bracketing.
Restricted passage values in the disjoint tubes are independent.
For bounded Lipschitz tests of the two groups, replacing the original
centered values by suffix values therefore factorizes their joint
expectation with error $O(e^{1/3})$ in the $\limsup_n$. Sending
$e\downarrow0$ gives independence of the limiting finite-dimensional
laws. Compact process tightness on the interior upgrades this to
independence of its entire limit and the boundary variable.
The independent second block and the localization already proved
then give the maximum of the two independent limits in the theorem.

All Poisson comparisons have bounded moments of every fixed order for
their maxima after normalization, as established in each case; their
values outside the relevant fixed neighborhoods contribute negligibly
by the coarse estimate and the total-count moment bound. Applying the
initial stochastic sandwich gives distributional convergence and
uniform integrability of every fixed power for the fixed-count and
iid-permuton versions alike.
\end{proof}

\paragraph{Transition windows.}
The same proof gives the following limits when the block fraction $p_n$
varies. Center here by $2\sqrt{\lfloor p_n n\rfloor}$, keeping the
denominator $n^{1/6}$. First let $r=2$, $p_n\to4/5$ and suppose
\[
 n^{1/6}(2\sqrt{1-p_n}-\sqrt{p_n})\longrightarrow g\in\mathbb R.
\]
With $d=(4/5)^{1/6}$ and $h=g/d^2$, the limiting law is
\[
   d\left[\mathcal A_{2\to1}(h)+(\max\{h,0\})^2\right].
\]
Indeed the additional linear term in the normalized boundary process
is $g z$; its quadratic coefficient converges to $-\sqrt{4/5}/4$.
For bounded $g$ the quadratic gap still controls every unit box
outside a fixed radius, uniformly. Using $s=-dz/2$, completing
the square and translating the stationary process gives
$d[\sup_{s\le h}(\mathcal A_1(s)-s^2)+h^2]$, which yields the formula
by the same Quastel--Remenik theorem.

For $r>2$ let $p_c=h_r^2/(1+h_r^2)$ and suppose
$n^{1/3}(p_n-p_c)\to\lambda\in\mathbb R$. The limiting law is
\[
 \max\left\{p_c^{1/6}\chi_2,\
 V_*-\lambda\frac{1-\sqrt{1-x_*}}{\sqrt{p_c}(1-p_c)}\right\},
\]
with independent branches and with $x_*,V_*$ evaluated at $p_c$.
At the interior maximizing point the $p$-derivative of
$S(x_*)-2\sqrt p$ equals the displayed negative coefficient of
$\lambda$, by the equal-shape identity. The $p$-perturbation of the
$x$-slope is $O(n^{-1/3})$, negligible on compact cut-coordinate
windows. Uniformly in the two fixed neighborhoods the new normalized
shape differs from its critical value by a bounded amount, so the
same quadratic and linear localization estimates apply. The Poisson
comparison, independence argument and moment bounds in both transition
windows remain valid for these bounded perturbations.

\paragraph{Comparison with homogeneous composition.}
At an interior maximum $S'(x_*)=0$ gives
$\kappa=d_1^2|c_1|=d_2^2|c_2|>0$. Let $T_i=d_i^3$.
Independent Airy$_2$ processes are reversible. By independent
increments, Airy marginals, and metric composition of the
directed landscape \cite{DOV},
\[
 \sup_z\left\{\sum_i d_i\mathcal A_i(c_i z)
        -\kappa^2(1/T_1+1/T_2)z^2\right\}
              \ \overset{d}=\ (T_1+T_2)^{1/3}\chi_2.
\]
Indeed the two terms with parabolas are the independent passage fields
from $(0,0)$ to $(\kappa z,T_1)$ and from that point to
$(0,T_1+T_2)$, up to reversing the arguments of the independent
processes. The quadratic coefficient in $V_*$ exceeds that of this
comparison by
\[
 b=\tfrac12 S''(x_*)+\sum_i d_i c_i^2
    =\sum_i\frac{\sqrt{p_iq_i(x_*)}\,q_i''(x_*)}{2q_i(x_*)}
    =\tfrac12 r(r-1)\sqrt{1-p}\,x_*^{r/2-2}.
\]
Both suprema are attained almost surely: for example the stationary
Airy processes have exponential tails for their maxima over translates
of a unit interval by \eqref{eq:lis-airy-box-tail} and convergence on
compacts, and both quadratic coefficients are strictly negative.
Almost surely neither maximum is attained at zero. Indeed increments
of each Airy$_2$ process on a compact interval are absolutely continuous
with respect to Brownian increments by
Corwin and Hammond \cite{CH}. Reflecting
one argument, taking independent copies, summing, and adding a smooth
deterministic drift preserves absolute continuity of the increments
with respect to those of a nondegenerate Brownian motion. Brownian
motion almost surely exceeds its value at zero arbitrarily close on
the right. Thus under the displayed coupling $V_*$ is strictly larger
than the homogeneous value almost surely for $r>1$, by testing at the
homogeneous maximizer; it is strictly smaller for $r<1$, by testing
at its own maximizer. For $r=1$ the two values agree. This comparison
identifies the effect of using the homogeneous center and scale fixed
by the two block masses. It leaves open comparisons under other affine
normalizations.

\paragraph{Smooth profiles.}
The raw-clock density of a differentiable positive rate profile $f$
is $\rho(x,t)=f(x)e^{-f(x)t}$. A smooth order isomorphism with
smooth inverse on a connected open rectangle changes the two coordinates
separately, up to swapping them. In fact its Jacobian and inverse
Jacobian have nonnegative entries, hence are both monomial. The choice
of diagonal or antidiagonal is locally constant by nonsingularity.
A separate change of coordinates can flatten the intensity only if it
factorizes, whereas $\partial_x\partial_t\log\rho=-f'(x)$. Consequently
a global reduction to homogeneous Poisson points by such a coordinate
change is possible only for a constant profile. For general twice
differentiable positive densities the large-deviation bounds of
Deuschel and Zeitouni \cite{DZi} concern
fixed relative deviations. The Luce variational theorem of
\href{https://arxiv.org/html/2610.30382v2#S1.SS6}{Borga--Dubach}
gives the first-order scale. Byun, Jung and Simm \cite{BJS} derive Airy and Bessel laws for a spatially inhomogeneous geometric last-passage model on a lattice. Their weights and passage problem differ from the independent Luce clocks here. A fixed-block Airy limit
also gives no uniform bound as the number of interfaces diverges.

\section{Near-constant rates and the scale of deterministic centering}
\label{sec:near-flat-tw}

\begin{theorem}[Uniform Tracy--Widom window]
\label{thm:near-flat-tw}
For positive triangular rates define the relative spread by
\[
 \delta_n=\frac{\max_i\lambda_{n,i}}{\min_i\lambda_{n,i}}-1.
\]
If $\delta_n=o(n^{-1/3})$, then $(L_n-2\sqrt n)/n^{1/6}$ converges to
$\chi_2$ in law and in all moments. Consequently the centered
version converges to $\chi_2-\mathbb E\chi_2$.
\end{theorem}

\begin{proof}
Write $\ell=\min_i\lambda_{n,i}$, $u=\max_i\lambda_{n,i}$.
Fix $D>0$, and let $b_n=\lceil4n\delta_n+C_D\log(2n)\rceil$,
so that $b_n=o(n^{2/3})$. Two couplings give lower and upper uniform
permutation comparisons, separately with failure probability $O_D(n^{-D})$.

For the lower comparison mark row $i$, given its clock $t$, with
probability $e^{-(u-\lambda_{n,i})t}$. Its mark probability is
$\lambda_{n,i}/u\ge(1+\delta_n)^{-1}$. Conditional on the set of
marks the retained clocks are iid of rate $u$. The mark count is at
least $n-b_n$ except with the stated probability by the binomial
Chernoff bound for independent failures. In their original label
order the first $n-b_n$ retained rows are a subsequence. Their LIS
has the uniform law $H_{n-b_n}$ conditional on sufficient marks;
on failure that comparison variable may be filled independently
with the same law.

For the upper comparison take an infinite stream of iid proposals of
rate $\ell$. For each row $i$ in order, accept the first new proposal
$t$ that passes an independent acceptance test of probability
$e^{-(\lambda_{n,i}-\ell)t}$. The accepted value has exactly the clock
density $\lambda_{n,i}e^{-\lambda_{n,i}t}$. The acceptance probability
is $\ell/\lambda_{n,i}\ge(1+\delta_n)^{-1}$, and the numbers of
trials in different rows are independent geometric variables. The
total number of proposals is at most $n+b_n$, except with the stated
probability: it is dominated by the time of the $n$th success in
Bernoulli trials with success probability $(1+\delta_n)^{-1}$.
In both tail estimates above the relevant binomial failure mean is
at most $(n+b_n)\delta_n$; for large $n$ this is less than $b_n/2$,
so $C_D$ can be chosen uniformly. The original word is then a
subsequence of the first $n+b_n$ iid proposals. Their LIS is
$H_{n+b_n}$, even though the stopping event may depend on the
proposals.

Both uniform comparisons, centered by $2\sqrt n$ and scaled by
$n^{1/6}$, converge to $\chi_2$ by \eqref{eq:two-step-bdj} and BDJ,
since $|\sqrt{n\pm b_n}-\sqrt n|=o(n^{1/6})$. Their CDF inequalities
with vanishing failure probability prove the claimed weak convergence.
Their respective lower and upper tails also bound the negative and
positive parts of the centered statistic in every fixed moment.
On failure use $0\le L_n\le n$ and increase $D$ as needed. These
bounds give uniform integrability of every fixed power, proving the
moment assertion.
\end{proof}

\begin{proposition}[First variation of the shape and the critical centering shift]
\label{prop:analytic-tilt}
Let $0\le g\le1$ be nonincreasing on $[0,1]$, and write $2d_\eta$ for
the variational value of the raw clock density at rates $1+\eta g$.
Uniformly in $g$, for $0\le\eta\le1/4$,
\[
 2d_\eta=2+\eta C(g)+O(\eta^2),\qquad
 C(g)=\int_0^1 g(x)\bigl(1+\log(1-x)\bigr)\,dx .
\]
For continuous nonincreasing $g_n:[0,1]\to[0,1]$, row rates
$1+\eta_n g_n((i-1)/n)$, and $0\le\eta_n=O(n^{-1/3})$, this gives
\[
 \frac{L_n-2\sqrt n-\eta_n\sqrt n\,C(g_n)}{n^{1/6}}
        \ \Longrightarrow\ \chi_2
\]
with convergence of all fixed absolute moments.
In particular, take the exact row rates $\lambda_{n,i}=1+\eta_n(1-i/n)$,
with $\eta_n\ge0$ tending to zero. If $n^{1/3}\eta_n\to c<\infty$, then
\[
 \frac{L_n-2\sqrt n}{n^{1/6}}\ \Longrightarrow\ \chi_2+\frac{c}{4}
\]
with convergence of all fixed absolute moments. If $n^{1/3}\eta_n\to\infty$,
then $(L_n-2\sqrt n)/(\eta_n\sqrt n)\to 1/4$ in each finite $L^p$,
$p\ge1$. Thus every positive critical amplitude in this analytic family
changes the law at the classical center.
\end{proposition}

\begin{proof}
Use the uniform maximizing clock graph $t_0(x)=-\log(1-x)$.
Substitution into the action for the perturbed density gives
\[
 2d_\eta\ge 2\int_0^1\sqrt{1+\eta g(x)}
                 \exp[-\eta g(x)t_0(x)/2]\,dx
          =2+\eta C(g)+O(\eta^2).
\]
For the upper bound define
\[
 G(t)=\int_0^t g(1-e^{-s})\,ds,\qquad
 B(t)=e^{-t-\eta G(t)},\qquad
 A(x)=\frac{\rho_\eta(x,t_0(x))}{B(t_0(x))}\quad(0\le x<1).
\]
At fixed $x$, the almost-everywhere derivative of
$\log(\rho_\eta(x,t)/B(t))$ is $\eta[g(1-e^{-t})-g(x)]$.
It is nonnegative before $t_0(x)$ and nonpositive afterwards.
Consequently $\rho_\eta(x,t)\le A(x)B(t)$, and Cauchy--Schwarz along
each increasing curve gives $2d_\eta\le2\sqrt{\int_0^1 A\,dx
\,\int_0^\infty B\,dt}$. Vertical segments contribute zero to the action.

Write $\bar g=\int_0^1g(x)\,dx$. Fubini's theorem and the substitution
$x=1-e^{-t}$ give $\int_0^\infty e^{-t}G(t)\,dt=\bar g$ and
$\int_0^1G(t_0(x))\,dx=\bar g$. Since
$A(x)=(1+\eta g(x))\exp[\eta(G(t_0(x))-g(x)t_0(x))]$, we have
\[
 \int_0^1 A\,dx=1+\eta\bigg(2\bar g-\int_0^1 g(x)t_0(x)\,dx\bigg)
                   +O(\eta^2),\qquad
 \int_0^\infty B\,dt=1-\eta\bar g+O(\eta^2).
\]
Since $0\le g\le1$ and $0\le G(t)\le t$, all integrated second
derivatives in the three Taylor expansions are bounded by a constant
times $\int_0^\infty (1+t^2)e^{-3t/4}\,dt$, uniformly in $g$ and
$\eta\le1/4$. The upper bound therefore has the same linear term as the
lower bound.

For the continuous $g_n$, divide each rate profile by its value at zero.
This preserves both the ranking and the variational value by a clock
change. The normalized profile is positive, continuous, nonincreasing,
and its endpoint ratio tends to one. Theorem~\ref{thm:steep-flat}
therefore gives the GUE limit and convergence of absolute moments at
center $2d_{\eta_n}\sqrt n$ and scale $(nd_{\eta_n}^2)^{1/6}$.
The expansion just proved has $d_{\eta_n}\to1$, and its centering error
is $O(\eta_n^2\sqrt n)=o(n^{1/6})$ in the critical window.

For $g(x)=1-x$ integration gives $C(g)=1/4$. To use the grid convention
$(i-1)/n$ exactly, the specified row rates are a common factor
$1-\eta_n/n$ times the samples of $1+\eta'_n g$, where
$\eta'_n=\eta_n/(1-\eta_n/n)$. The same application of
Theorem~\ref{thm:steep-flat} holds for every $\eta'_n\to0$ at the
variational center. Now $2d_{\eta'_n}=2+\eta'_n/4+O((\eta'_n)^2)$. In the critical
regime the normalized deterministic shift tends to $c/4$.
In the supercritical regime the centered fluctuation has $L^p$ norm
at most $C_p n^{1/6}=o(\eta_n\sqrt n)$.
\end{proof}

\section{A smooth increasing profile with two maximizing curves}
\label{sec:smooth-coexistence}

\begin{proposition}
Some positive $C^\infty$ rate profile $f$ on $[0,1]$, with
$\inf f'>0$, has at least two distinct maximizing curves for its LIS
shape functional.
\end{proposition}

\begin{proof}
Use clock coordinate $y=1-e^{-t/2}$. For rates $f\ge1$ the row density
$\rho_f(x,y)=2f(x)(1-y)^{2f(x)-1}$ extends continuously to the top
edge whenever $f$ is continuous. The action of a completed increasing
curve $\gamma=(X,Y)$ from $(0,0)$ to $(1,1)$ is
$2\int\sqrt{\rho_f(X,Y)X'Y'}$. Such curves, parametrized by $X+Y$,
form a compact family in the uniform metric. For continuous density the
action is upper semicontinuous. Indeed, on each parameter interval it
is at most twice the maximum of $\sqrt\rho$ along that piece times
$\sqrt{\Delta X\Delta Y}$. The sums of these bounds on dyadic partitions
converge to the action by continuity and Lebesgue differentiation.
The curves passing through $x=\alpha$ at some height with
$u=(1-y)^2$ in a prescribed closed set form a closed family. Their
maximum is therefore attained.

Fix $r>2$. With rates $1$ before $\alpha$ and $r$ after it, the
maximum constrained to cross at survival coordinate $u=e^{-t}$ is
\[
 2G_\alpha(u)=2\sqrt\alpha\sqrt{1-u}
              +2\sqrt{1-\alpha}\,u^{r/2}.
\]
Indeed each constant block becomes a uniform rectangle in its own
clock distribution coordinate, where Cauchy--Schwarz is attained by a
straight line. At $\sqrt{\alpha_c}=h_r\sqrt{1-\alpha_c}$, the
factorization in Section~\ref{sec:two-step-tw} shows that the only
maximizers are $0$ and $u_*=1-(r-1)^{-2}$. Choose disjoint closed
neighborhoods $I_0,I_*$ of these points in $[0,1]$, separated by
a nonempty interval. The maximum outside their relative interiors has
a strictly positive gap at $\alpha_c$. Shrink $I_0$ if necessary:
since $r>2$, $G_\alpha(u)<G_\alpha(0)$ for all $u\in I_0\setminus
\{0\}$ uniformly for $\alpha$ near $\alpha_c$. Choose nearby
$\alpha_-<\alpha_c<\alpha_+$ so the gap outside the two interiors
persists throughout this parameter interval. At $\alpha_-$ the maximum
in $I_*$ strictly exceeds the one in $I_0$, by testing $u_*$; at
$\alpha_+$ the strict reverse holds by uniqueness of the boundary
maximum.

Let $b$ be a smooth nondecreasing cutoff, zero on $(-\infty,0]$ and
one on $[1,\infty)$. Replace the two-step profile by
\[
 f_{\alpha,\varepsilon,\sigma}(x)
 =1+(r-1)b((x-\alpha)/\varepsilon)+\sigma x .
\]
With $\sigma=0$, any curve's action changes by at most
$2\sqrt{2r\varepsilon}$: the two densities agree outside the strip of
width $\varepsilon$, and either strip action lies between zero and
this bound by Cauchy--Schwarz. Adding $\sigma x$ changes all actions by
$o(1)$ uniformly as $\sigma\downarrow0$, since
$(a,y)\mapsto\sqrt{2a(1-y)^{2a-1}}$ is uniformly continuous on
$[1,r+1]\times[0,1]$ and $\int\sqrt{X'Y'}\le1$. Choose positive
$\varepsilon,\sigma$ small enough to preserve both strict endpoint
inequalities and the intervening gap to curves crossing outside the
two interiors.

For either closed neighborhood the constrained maximum for this fixed
smooth family is continuous in $\alpha$. Indeed, between nearby cuts
use the increasing piecewise affine map of $[0,1]$ taking one cut to
the other and fixing both endpoints. Applying it to $X$ preserves the
crossing height and is bijective on the two constrained families. Its
two slopes tend to one and the pulled-back row densities converge
uniformly, giving a uniform $o(1)$ change in action. The two constrained
maxima thus agree at some intermediate cut and, by the gap, both are
global. No single curve attains both: its intersection with the cut is
an interval of heights and would include a forbidden intermediate
crossing. The resulting smooth profile has $f'\ge\sigma>0$.
\end{proof}

This construction establishes deterministic nonuniqueness in the
increasing-rate orientation. The fluctuation law in the companion
manuscript is indexed by the maximizing curves: stable curves give
independent landscape contributions, and a degenerate global maximum
gives a Gumbel limit \cite[Theorem~1.1 and \S\S19--23]{Regular}.

\section{Stability under changes of the rates}\label{sec:lis-rate-stability}

For a sequence of independent exponential scores $X_i$ with rates
$\theta_i>0$, let $L^\uparrow(X)$ and $L^\downarrow(X)$ be the lengths
of its longest increasing and decreasing subsequences in label order.
These are the two subsequence lengths of the Luce ranking. We use
$L^\pm$ for either choice, with the same choice on both sides of a
comparison.

\begin{theorem}[Coupled subsequence lengths]\label{thm:lis-rate-stability}
Suppose the labels can be partitioned into sets $I_j$, with
$m_j=|I_j|$, on each of which the largest rate is at most $K$ times
the smallest rate. Suppose positive rates $\theta'_i$ satisfy
$\max_i|\log(\theta'_i/\theta_i)|\le\delta\le1$.
There is a coupling, valid simultaneously for both signs, such that
\[
 \mathbb E|L^\pm(X)-L^\pm(X')|
       \le C_K \delta \sum_j\sqrt{m_j}.
\]
More precisely, with $\delta_i=|\log(\theta'_i/\theta_i)|$ define
\[
 A=\sum_j\int_0^\delta
          \sqrt{\#\{i\in I_j:\delta_i\ge t\}}\,dt .
\]
For every finite $p\ge1$ the same coupling satisfies
\[
 \|L^\pm(X)-L^\pm(X')\|_p\le C_{K,p}(A+A^{1/p}).
\]
Either rate vector may be multiplied by a common scalar before the
comparison, since that operation preserves its ranking.
\end{theorem}

\begin{proof}
In row $i$ write $a_i=\min(\theta_i,\theta'_i)$,
$b_i=\max(\theta_i,\theta'_i)$. Both score densities dominate
$h_i(x)=a_i e^{-b_i x}$ for $x>0$. With probability $a_i/b_i$ use
one common sample of density $b_i e^{-b_i x}$ for both scores.
Otherwise sample from their respective normalized residual densities.
Perform the couplings independently over the rows, and call a common
sample marked. For $\lambda=\theta_i$ or $\theta'_i$, conditional on
the corresponding score being $x$, the probability of an unmarked row
is
\[
 1-\frac{a_i}{\lambda}e^{-(b_i-\lambda)x}
 \le C\delta_i(1+\lambda x).
\]
Indeed $1-a_i/\lambda\le\delta_i$ and
$b_i/\lambda-1\le e^{\delta_i}-1\le(e-1)\delta_i$.
When the rates agree the scores agree almost surely.

We first bound the weight of any monotone subsequence restricted to
$m$ rows whose rates belong to $[a,Ka]$. For $k=0,1,\ldots$ let
$H_k$ be the maximum length of a subsequence of the chosen sign using
these rows with $k\le aX_i<k+1$. For $s$ prescribed labels in their
natural order, the probability of scores in that band with the required
relative order is at most $(Ke^{-k})^s/s!$. This follows by integrating
the product density, bounded above by $(Ka e^{-k})^s$, on an ordered
simplex of volume $a^{-s}/s!$. Consequently
\[
 \mathbb P(H_k\ge s)\le\frac{(Km e^{-k})^s}{(s!)^2},
 \qquad \mathbb E H_k\le C\sqrt{Km e^{-k}}.
\]
For $v=Km e^{-k}\le1$ the sum of the probability bounds is at most
$Cv$. For $v>1$, sum trivially up to $2e\sqrt v$ and use
$s!\ge(s/e)^s$ beyond that point. The integral estimate holds for
both signs and for arbitrary positions of the $m$ labels. If $P$ is
any monotone subsequence of that sign, then
\[
 \sum_{i\in P\text{ among these rows}}(1+\theta_iX_i)
 \le\sum_{k\ge0}(1+K(k+1))H_k.
\]
The right side has expectation at most $C_K\sqrt m$. In fact its
$L^p$ norm is at most $C_{K,p}\sqrt m$ for every fixed $p\ge1$.
For $p\ge2$ the same tail sum, weighted by
$s^p-(s-1)^p$, gives $\|H_k\|_p\le C_p(\sqrt v+v^{1/p})$.
Use Minkowski's inequality and sum the exponentially decaying bands,
noting $m^{1/p}\le\sqrt m$ for $m\ge1$. Smaller norms are bounded by
the second norm, and empty sets contribute zero.

Fix a measurable choice of a longest subsequence of $X$, for example
the lexicographically first one. Its marked labels still form a
subsequence of $X'$. The positive part of the loss is therefore at
most its number of unmarked labels. Condition on the full score vector
$X$ and apply the conditional failure bound. Integrating the identity
$\delta_i=\int_0^\delta\mathbf 1_{\{\delta_i\ge t\}}\,dt$ and applying
the band estimate on each deterministic subset of $I_j$ bounds the
expected loss by the asserted integral. More generally let $G$ be the
number of unmarked labels in this chosen subsequence. Given $X$, its
indicators are independent Bernoulli variables, and their conditional
mean $\mu$ is bounded by the corresponding weighted optimal cost.
Minkowski's inequality for the integral over deterministic subsets
and the preceding band estimate give $\|\mu\|_p\le C_{K,p}A$.
For a Bernoulli sum, $\mathbb E[G^p\mid X]\le C_p(\mu+\mu^p)$:
expand integer moments in falling factorials, bounding each factorial
moment by the corresponding power of $\mu$. For noninteger $p$ use
the next integer moment, directly if $\mu\le1$ and by Jensen's
inequality if $\mu>1$. Thus $\|G\|_p\le C_{K,p}(A^{1/p}+A)$.
Repeat with $X'$ to bound the opposite loss. The rates of $X'$ in
every $I_j$ have ratio at most $e^2K$, so all constants have the
asserted dependencies.
\end{proof}

For globally comparable rates take one set in the theorem. If, in
terminal label coordinates, the rate ratio on each dyadic shell
$(2^{j-1},2^j]$ is bounded by $K$ (including a possible partial last
shell), their square-root sizes sum to $O(\sqrt n)$. This includes
ordinary Sukhatme rates, positive fixed powers of these rates, and
arrays with $c a_n i^\gamma\le\theta_i\le C a_n i^\gamma$ in terminal
coordinates for fixed $c,C>0$, $\gamma>0$, and any $a_n>0$. In all
these cases the expected discrepancy is $O_K(\delta\sqrt n)$.
If $\delta=o(n^{-1/3})$, the difference divided by $n^{1/6}$ tends to
zero in every finite $L^p$. This transfers any edge limit and finite
moment convergence at that scale already
proved for the reference array, with its deterministic centering or
with each law centered by its own expectation. In particular perturbing
equal rates gives the GUE Tracy--Widom law for either sign by the
uniform-permutation theorem of Baik--Deift--Johansson
\cite{BaikDeiftJohansson1999}. For the law centered by its expectation,
the limiting Tracy--Widom variable is centered by its own mean.

\subsection{A comparison with iid permuton samples}

For positive $f$ on $[0,1)$ let $L^\pm_{n,f}$ be the subsequence
length for the deterministic rates $f((j-1)/n)$, $1\le j\le n$. Define
$\widehat L^\pm_{n,f}$ by drawing $n$ iid points as follows: sample
$U$ uniformly on $(0,1)$ and, given $U$, draw a clock with rate $f(U)$.
Rank each coordinate of the points. Applying the common unconditional
clock distribution function to their heights does not change the
permutation and makes the second marginal uniform. These are thus
subsequence lengths of an iid sample from the Luce permuton. Conditional
on the ordered first coordinates $U_{(j)}$, their permutation is a
Luce ranking with rates $f(U_{(j)})$, as in
\href{https://arxiv.org/html/2610.30382v2#S3.SS1}{Borga--Dubach,
Lemma 3.1}.

If $\log f$ is Lipschitz on $[0,1)$, the two models can be coupled so
that for every fixed $p\ge1$,
\[
 \|L^\pm_{n,f}-\widehat L^\pm_{n,f}\|_p=O_{f,p}(1).
\]
If, more generally, $g(u)=f(1-u)$ obeys
\begin{equation}\label{eq:lis-log-depth}
 |\log g(u)-\log g(v)|\le K|\log u-\log v|,\qquad 0<u,v\le1,
\end{equation}
then the coupled bound is $O_{K,p}(\log(en))$. In particular it holds
for all fixed power profiles $f(x)=(1-x)^\gamma$, including ordinary
Sukhatme rates. Both bounds are $o(n^{1/6})$ in every finite $L^p$.
Thus an edge-scale distribution or moment limit in either model
transfers to the other with the same normalization. This implication
also holds with each statistic centered at its own mean.

For the regular case choose the canonical independent exponentials for
the deterministic rows independently of all the $U$'s. Given the
ordered coordinates, couple each new row conditionally to its canonical
score using the common-subdensity coupling above. This keeps the canonical
score vector independent of the ordered coordinates and gives the
correct conditional law of the sample scores. The largest log-rate
discrepancy $\Delta$ is bounded by the Lipschitz constant times
$\max_j|U_{(j)}-(j-1)/n|$. The Dvoretzky--Kiefer--Wolfowitz bound \cite{DKW} for
the uniform empirical distribution function gives
$\|\sqrt n\,\Delta\|_q=O_{f,q}(1)$ for every fixed $q\ge1$.
Indeed each quantile difference is at most $1/n$ plus the maximum
empirical distribution function error. On $\Delta\le1$, one block
in Theorem~\ref{thm:lis-rate-stability} bounds the conditional $p$-th
moment by $C_{f,p}[(\sqrt n\,\Delta)^p+\sqrt n\,\Delta]$.
On $\Delta>1$ the length difference is at most $n$, and the probability
is $O_{f,q}(n^{-q/2})$ for every fixed $q$. This proves the first bound.

For \eqref{eq:lis-log-depth} use terminal indices $i=n+1-j$.
Let $S_i$ be the partial sums of $n+1$ independent mean-one exponential
variables. The uniform spacings representation gives the joint law
\[
 \big(1-U_{(n+1-i)}\big)_{i=1}^n
        \ \overset{d}=\ \big(S_i/S_{n+1}\big)_{i=1}^n .
\]
It follows by normalizing $n+1$ independent exponentials, whose
proportions have the constant Dirichlet density on the unit simplex.
Compare $g(i/n)$ with $g(S_i/S_{n+1})$ on shells
$m\le i<2m$, $m=1,2,4,\ldots$, truncated at $n$. The deterministic
rate ratio on each shell is at most $2^K$. Write
\[
 V_m=\max_{m\le i<2m,\,i\le n}|S_i-i|/m,qquad
 W_n=|S_{n+1}-n|/n .
\]
For every fixed $q\ge1$,
$\|V_m\|_q\le C_q m^{-1/2}$ and $\|W_n\|_q\le C_q n^{-1/2}$.
For example, for even $q\ge2$ expansion of the $q$-th centered
moment of the sum gives $O_q(m^{q/2})$, since contributing terms have
each index repeated at least twice. Apply Doob's maximal inequality to
the centered partial sums and use a larger even moment for smaller $q$.

Fix $a_K>0$ so small that $|y-1|\le a_K$ implies
$|\log y|\le2|y-1|$ and $4K a_K\le1$. On the event
$V_m,W_n\le a_K$, the largest log-rate discrepancy in this shell
satisfies $\Delta_m\le2K(V_m+W_n)\le1$. Conditional on the partial
sums, consider a longest chain in either full score vector. The number
of its unmarked rows in this good shell has conditional $p$-th moment
at most
\[
 C_{K,p}\big[(\sqrt m\,\Delta_m)^p+\sqrt m\,\Delta_m\big].
\]
This is precisely the band and conditional Bernoulli estimate in the
proof of Theorem~\ref{thm:lis-rate-stability}, applied to the
restriction of the full optimal chain to this shell. No assumption
about the rates outside this shell enters the estimate. On a bad shell
use the deterministic bound $m$ on the number of affected rows.
By the preceding moment bounds the bad-shell probability is at most
$C_{K,q}m^{-q/2}$. Taking $q>2p$, the unconditional $L^p$ cost of
each shell is $O_{K,p}(1)$. Restrict the full optimal chain to all its
marked rows, which preserve their order in both vectors. Summing the
shell losses by Minkowski's inequality and allowing either direction
of comparison proves the logarithmic bound.

\section{A bound at the edge scale for finitely many rate blocks}
\label{sec:lis-finite-blocks}

Consider $d$ contiguous blocks of $n_j$ labels with
$\sum_j n_j=n$, and suppose the scores in block $j$ are iid with a
continuous strictly increasing distribution function $F_j$ on their
common score interval. This includes arbitrary choices of a positive
constant Luce rate in each block. We give the proof for increasing
subsequences; replacing every score by its negative gives the
decreasing version with the corresponding reflected distributions.
Write $D_n$ for
\[
 2\max_{-\infty=y_0\le y_1\le\cdots\le y_d=+\infty}
       \sum_{j=1}^d
       \sqrt{n_j\big(F_j(y_j)-F_j(y_{j-1})\big)} .
\]
The cuts lie in the extended score line. Compactness gives a maximum.
For every fixed $d$ and every $1\le p<\infty$,
\begin{equation}\label{eq:lis-finite-block-edge}
 \|L^\uparrow-D_n\|_p
     =O_{d,p}\big(n^{1/6}(\log(en))^{2/3}\big).
\end{equation}
No separation between distinct block rates is required.

To see this, first consider the LIS $\ell_m$ of a uniform permutation.
For $m\le n$ and any fixed $D>0$, outside an event of probability
$O_D(n^{-D})$,
\[
 |\ell_m-2\sqrt m|\le C_D n^{1/6}(\log(en))^{2/3},
\]
uniformly in the choice of $m$. Here only a tail estimate for each
individual $m$ is used. The lower tail follows from
\cite[(1.7)]{BaikDeiftJohansson1999}; a threshold below zero has zero
probability. For the upper tail use Seppäläinen's Poissonized bound as stated in
\cite[(1.18)--(1.19)]{BaikDeiftJohansson1999}. At mean $M^2$,
$M=\lceil\sqrt m\rceil\ge1$, it bounds the chance of exceeding
$\lfloor xM\rfloor$ by $\exp(-M I(x))$, $x\ge2$, where
$I'(x)=2\operatorname{arcosh}(x/2)$ and $I(2)=0$.
The probability of at least $m$ Poisson points is bounded below by an
absolute positive constant, by the Poisson CLT as $M\to\infty$ and
the finitely many remaining cases. Adding iid points cannot reduce the
LIS. This transfers the bound to $m$ points up to a constant factor.
Since $I(2+z)\ge c\min(z^{3/2},z)$ for $z\ge0$, taking a threshold
$2\sqrt m+T$ with $T\ge6$ bounds its upper tail by
$C\exp[-c\min(T^{3/2}n^{-1/4},T)]$; rounding the threshold changes
$T$ by at most three. The case $m=0$ is immediate.

For each block transform its scores by $F_j$. For any interval
with endpoints on the grid $\{0,1/n,\ldots,1\}$, the number $M_I$ of
scores in it is binomial with mean $\mu_I=n_j|I|$. The binomial
Bernstein inequality gives $|\sqrt{M_I}-\sqrt{\mu_I}|
\le C_D\sqrt{\log(en)}$ except with probability $O_D(n^{-D})$;
for example, first bound $|M_I-\mu_I|$ by
$C_D(\sqrt{\mu_I\log(en)}+\log(en))$, and distinguish
$\mu_I\le\log(en)$ and $\mu_I>\log(en)$. Conditional on $M_I$, the
relative order of the scores in the interval is uniform. Apply the
preceding two-sided bound conditionally, uniformly in $M_I$. There
are $O(d n^2)$ grid intervals. A union bound with an increased $D$
gives the resulting estimate simultaneously. Any other interval lies
between its inner and outer grid approximations; an empty inner interval
is allowed. Their binomial means differ by at most four, which changes
the square-root center by at most two. Thus the LIS for every interval
in each block differs from twice the square root of its mean occupancy
by $O_D(n^{1/6}(\log(en))^{2/3})$, simultaneously.

The LIS of all blocks equals the maximum of the sum of the blockwise
LIS lengths on the successive intervals $(y_{j-1},y_j]$. Any increasing
subsequence supplies admissible cuts between the groups of scores it
uses, and optimal subsequences on successive intervals can be
concatenated. Applying the simultaneous bound before maximizing gives
\eqref{eq:lis-finite-block-edge} outside an event of probability
$O_D(n^{-D})$. The deterministic bound $L^\uparrow\le n$ and
$D_n\le2\sqrt{dn}$ gives the claimed $L^p$ estimate by taking $D>p$.

\section{Several rate blocks and the directed landscape}
\label{sec:lis-several-blocks}

Fix $k\ge2$, proportions $p_i>0$ summing to one, and rates
$\lambda_i>0$. Use consecutive blocks of $np_i+O(1)$ rows with the
indicated rates. Write $F_i(t)=1-e^{-\lambda_i t}$, and let
$t_0=0\le t_1\le\cdots\le t_{k-1}\le t_k=\infty$. Define
\[
 Q_i(t)=F_i(t_i)-F_i(t_{i-1}),\qquad
 S(t)=2\sum_{i=1}^k\sqrt{p_iQ_i(t)}.
\]
Denote by $L_n$ the global LIS, and by $\mathcal L$ the standard
directed landscape, whose time-one point-to-point marginal is GUE
Tracy--Widom.

\begin{theorem}\label{thm:lis-several-blocks}
Suppose $S$ has a unique maximizing vector $t^*$, with every finite
cut strictly inside $(0,\infty)$, the cuts strictly increasing, and
$D^2S(t^*)$ negative definite. Put $Q_i=Q_i(t^*)$,
$T_i=\sqrt{p_iQ_i}$, $b_i=\sum_{h\le i} T_h$, $b_0=0$, and
\[
 w_j=\sqrt{p_j/Q_j}\, F'_j(t_j^*)
     =\sqrt{p_{j+1}/Q_{j+1}}\, F'_{j+1}(t_j^*)>0
       \qquad(1\le j<k).
\]
With $y_0=y_k=0$, the normalized length
$(L_n-\sqrt n S(t^*))/n^{1/6}$ converges in law and in every finite
absolute moment to
\begin{equation}\label{eq:lis-several-landscape}
 \sup_{y\in\mathbb R^{k-1}}\left\{
  \sum_{i=1}^k \mathcal L(y_{i-1},b_{i-1};y_i,b_i)
  +\sum_{j=1}^{k-1}\frac{2(\lambda_{j+1}-\lambda_j)}{w_j}\,y_j^2
 \right\}.
\end{equation}
The same law holds for iid samples of size $n$ from the associated
permuton. Every positive nonincreasing sequence of block rates satisfies
the hypotheses. For every fixed proportion vector the hypotheses hold on an
open neighborhood of the constant rate vector.
\end{theorem}

\begin{proof}
First coordinate order is fixed within each block. As in
Section~\ref{sec:lis-two-step-gluing}, randomizing those coordinates
independently and applying $F_i$ to heights gives independent uniform
square samples. At a prescribed cut vector the maximal score is the sum
of the $k$ within-block rectangle lengths, with respective heights
$Q_i(t)$. Maximizing over cuts gives the global length, up to a bounded
error if the convention for cut equality is changed. Use the simultaneous
Poisson count sandwich of Section~\ref{sec:lis-two-step-gluing}, now in
the fixed $k$ blocks, with respective intensities
$m_i=np_i+O(\sqrt n\log n)$. It also brackets the multinomial block
counts of an iid permuton sample. The perturbation of every total
deterministic shape is $O(\log n)$.

Put $\sigma_i=T_i^{1/3}$ and let $t_j=t_j^*+n^{-1/6}z_j$ for the
finite cuts, taking endpoint displacements $z_0=z_k=0$. In block $i$
translate its reference lower height to zero and transpose the axes.
The linear change to unit Poisson intensity gives
horizontal spatial distances $\sqrt{m_iQ_i}\,\Delta F_i/Q_i$ from
the reference endpoints and a fixed time length $s_i=\sqrt{m_iQ_i}$.
The planar Poisson landscape theorem of
Dauvergne and Vir\'ag \cite[Corollary~13.6 and Theorem~13.8(3)]{DV}
uses space unit $2s_i^{2/3}$ and height unit $s_i^{1/3}$.
Consequently the start and end spatial coordinates tend, uniformly on
compact sets of $z$, to
\[
 u_i=\frac{\sigma_i F'_i(t_{i-1}^*)}{2Q_i}\,z_{i-1},
 \qquad
 v_i=\frac{\sigma_i F'_i(t_i^*)}{2Q_i}\,z_i,
\]
where the first start and final end are fixed at zero.
The height multiplier is $s_i^{1/3}/n^{1/6}\to\sigma_i$.
Thus after centering by the individual exact shapes, the limit of the
sum on compact sets is
\[
 \sum_i\sigma_i
 \big[\mathcal L_i(u_i,0;v_i,1)+(v_i-u_i)^2\big],
\]
with independent time-one sheets $\mathcal L_i$. The compensating
square comes from subtracting the exact rectangle shape in place of
its tangent. Restoring the total shape relative to its optimum adds
$\tfrac12 z^{\mathsf T}D^2S(t^*)z$, since the first derivative vanishes.

For global localization, compactify each cut by $1-e^{-t_j}$.
The shape extends continuously to the closed ordered simplex. Outside
any fixed neighborhood of its unique maximizer there is a strict
macroscopic gap. The coarse bound of
Section~\ref{sec:lis-two-step-gluing} applies uniformly to all height
intervals in each block with error $O_D(n^{1/6+\eta})$ outside an
event of probability $O_D(n^{-D})$, for every $D,\eta>0$. In detail,
use a mesh of width $1/m_i$ for both height endpoints and Poisson
Bernstein bounds for the square roots of all interval counts.
For intervals between mesh points, enlarge or shrink to grid
endpoints; the square roots of their mean counts differ by $O(1)$.
Conditional on a total count $N=O(n)$, any consecutive deterministic
set of $j$ height ranks induces a uniform permutation of size $j$,
and there are at most $(N+1)^2$ such sets. The uniform permutation
moment bound and a union bound finish the estimate. Count tails have
all the required moments, so the discarded events contribute
negligibly to every fixed normalized moment.

Near the optimum the shape gap is at least $c\|t-t^*\|^2$. Cover
rescaled cut space by unit cubes with integer lower corners $J$.
In each cube recenter the separate Poisson rectangles at that cube's
reference cuts. The reference heights are uniformly bounded below,
and all start and end spatial increments in landscape units are
bounded. The two-ended compact-box exponential bound (13.7) of
Dauvergne--Vir\'ag therefore applies uniformly there to each centered
rectangle score. The exact-shape centering changes the bound by a
bounded amount in these units. A union bound gives probability at most
$C\exp[-c(B+\|J\|^2)]$ that its normalized score exceeds $B\ge0$.
For comparison with the score $-B$ use the same estimate with
$\|J\|^2$ large relative to $B$. Since the number of cubes with
$j\le\|J\|<j+1$ is $O_k((1+j)^{k-2})$, the summable bound localizes
the maximum to a tight set of $z$. The reference score controls the
lower tail. This proves convergence of maxima, uniform integrability
of every fixed power, and almost sure attainment of the limiting
supremum (equivalently, pass the cube bounds to the limit and use
Borel--Cantelli). The Poisson sandwiches transfer these conclusions
to both sampling schemes.

To rewrite the limit, the two expressions for $w_j$ are precisely the
stationarity equation at the $j$th cut. Set $y_j=w_jz_j/2$. Then
$\sigma_i^2u_i=y_{i-1}$ and $\sigma_i^2v_i=y_i$. The landscape
$1{:}2{:}3$ scaling and its independent time slabs identify the
uncorrected terms $\sigma_i\mathcal L_i(u_i,0;v_i,1)$ with the
successive landscape increments in \eqref{eq:lis-several-landscape}.
For the deterministic correction, differentiating $S$ twice gives
\[
 \tfrac12 z^{\mathsf T}D^2S(t^*)z+\sum_i\sigma_i(v_i-u_i)^2
  =\tfrac12\sum_{j<k} w_j
    \left(\frac{F''_j(t_j^*)}{F'_j(t_j^*)}
    -\frac{F''_{j+1}(t_j^*)}{F'_{j+1}(t_j^*)}\right) z_j^2 .
\]
The identity $F_i''/F_i'=-\lambda_i$ yields the claimed formula.

To verify the hypotheses for all nonincreasing block rates, introduce
$a_j=e^{-\lambda_jt_j}$, $a_0=1$, $a_k=0$ and write $r_i=\lambda_i/\lambda_{i-1}\le1$ for $i\ge2$.
We have $Q_1=1-a_1$ and $Q_i=a_{i-1}^{r_i}-a_i$ for $i\ge2$.
Each $Q_i$ is concave in $a$, so the closed feasible set
$\{a\in[0,1]^{k-1}:Q_i\ge0\ \forall i\}$ is convex. If any $Q_i$
vanishes at a candidate maximum, mix its vector with one having
all $Q_i>0$, giving the interior vector weight $\epsilon$. A zero
term gains at least a constant times $\sqrt\epsilon$, while concavity
bounds the loss from each positive term by $O(\epsilon)$. Thus every
maximum has all $Q_i>0$, forcing all cuts finite, positive and strictly
ordered. In this interior the negative Hessian of $S$ dominates a
positive weighted sum of the Gram forms
$(\nabla Q_i\cdot z)^2$ for $i<k$, by the chain rule and concavity of
$Q_i$. Their gradients span because the Jacobian in $a$ is triangular
with diagonal $-1$. This gives strict concavity and uniqueness, and at
the stationary point the invertible change to raw clock cuts preserves
negative definiteness.

Finally, when all rates are equal, in their common distribution
coordinate the shape maximizes $2\sum_i\sqrt{p_i\Delta_i}$ over
height increments $\Delta_i\ge0$ summing to one. Its unique maximizer
is $\Delta_i=p_i$ by Cauchy--Schwarz, with negative definite Hessian
in the interior cut coordinates. The compactified shapes vary
uniformly with the rates and in $C^2$ near these interior cuts. Local
strict concavity and the strict gap outside a small neighborhood
therefore persist under every sufficiently small perturbation.
\end{proof}

In the coupling of \eqref{eq:lis-several-landscape}, dropping the
quadratic insertions yields
$\mathcal L(0,0;0,b_k)\overset d=b_k^{1/3}\chi_2$ by metric
composition. If the rates are nondecreasing with at least one strict
jump, the limit in \eqref{eq:lis-several-landscape} is almost surely
strictly larger than this homogeneous comparison variable. For
nonincreasing rates with a strict jump it is strictly smaller.
Indeed at a fixed interface $b_j$ the homogeneous optimal crossing
cannot equal zero: maximizing over all the other interfaces gives two
independent parabolic Airy$_2$ slices, whose sum has Brownian
absolutely continuous increments locally by
Corwin and Hammond \cite{CH}, and hence
almost surely exceeds its value at zero somewhere nearby. For positive
insertions test a homogeneous maximizing vector; for negative
insertions equality would force a maximizing vector for the perturbed
problem to be a homogeneous optimizer with zero crossing at a strict
jump. The comparison uses the scale $b_k^{1/3}$ and makes no assertion
about other affine normalizations.

\section{A unique maximizing curve for regular nonincreasing rates}
\label{sec:regular-optimum}
Let $f\in C^1([0,1])$ be positive and nonincreasing. The raw-clock
form of the first-order action for clocks of sampled rates $f(i/n)$ is
\[
 J(t)=2\int_0^1\sqrt{f(x)e^{-f(x)t(x)}t'_{\rm ac}(x)}\,dx,
\]
over nondecreasing clock graphs, including zero-action vertical segments
\cite[Lemma~3.14]{BD}. Set $a=-f'/f\ge0$, $h(w)=-w\log w$ on $[0,1]$,
and $h(0)=0$. The transformed variable $w=e^{-f(x)t(x)}$ satisfies
\begin{equation}\label{eq:regular-state}
 dw=(a h(w)-c)\,dx-d\nu,\qquad c=f w\,t'_{\rm ac}\ge0,\qquad
 J=2\int_0^1\sqrt c\,dx .
\end{equation}
Here $\nu$ is a nonnegative singular measure. Initial and final
downward jumps complete the path from $w(0-)=1$ to $w(1)=0$.
For a finite clock graph these statements follow by the chain rule for
monotone functions, applied on compact intervals. They persist at
infinite clock time by taking the one-sided limit and setting $w=0$.
In particular $w$ has bounded variation: its positive variation is
at most $\int a/e$ and its negative variation is bounded by that
quantity plus one.

\begin{theorem}\label{thm:regular-optimum}
The action has a unique maximizing clock graph on $[0,1)$ up to
zero-action endpoint completion. It is continuously differentiable,
strictly increasing, starts at zero, and diverges at one. It is
$t_*=-\log(w_*)/f$, where
\begin{equation}\label{eq:regular-shoot}
 w_*'=a h(w_*)-q^{-2},\qquad q'=a(1+\log w_*)q,\qquad
 w_*(0)=1,\quad w_*(1)=0,
\end{equation}
and $q$ has a finite positive limit at one. More precisely,
$w_*(x)\sim(1-x)/q(1)^2$. The value of the optimum is
$2\int_0^1q^{-1}\,dx$.
\end{theorem}
\begin{proof}
Temporarily choose $q(0)=b>0$. The equations have a unique local
solution while $w>0$ and $q>0$. The vector field at $w=1$ points inward,
so $w\le1$. Write $A=\max a$. For $x\le1$, $q(x)\le b e^A$.
For sufficiently small $b$, $w'\le A/e-e^{-2A}/b^2<-2$, so the
solution reaches zero before one. For large $b$, use $r=q/b$. The
equations for $(w,r)$ have parameter $b^{-2}$ in the first equation.
At parameter zero the solution is $w=1$, $r=\exp(\int_0^x a)$.
Continuous dependence in a neighborhood of that trajectory gives
$w>0$ throughout $[0,1]$ when $b$ is large.

Here are details at the singular boundary of the shooting problem.
For $b$ in a compact subinterval of $(0,\infty)$, the uniform upper
bound on $q$ gives constants $k,\epsilon>0$ such that $w'\le-k$
as soon as $w\le\epsilon$. Until then the equation for $\log q$ has
bounded derivative, uniformly for $x\le1$. During the final descent,
\[
 \int |\log w(x)|\,dx\le k^{-1}\int_0^\epsilon |\log u|\,du .
\]
Consequently $q$ stays uniformly bounded below as well. A trajectory
can end early only by hitting $w=0$, which it reaches with finite
negative limiting derivative. Parameters giving a hit strictly before
one form an open set: choose a preceding level with $w$ so small that
$w/k$ is less than the time left to one, and use continuous dependence
up to that level. Parameters giving a positive value at one also form
an open set. Both sets are nonempty and disjoint. By connectedness a
parameter between them gives a first hit at one. For this solution
$q$ has a positive finite limit there and $w'\to -q(1)^{-2}$.
The identity in \eqref{eq:regular-state} gives
$t_*'=1/(f w_*q^2)>0$. The resulting clock graph is admissible.

For any competing graph write $c_*=q^{-2}$, and set
$H(w,w_*)=h(w_*)+h'(w_*)(w-w_*)-h(w)$.
Since $h''(w)=-1/w\le-1$, continuity gives
$H(w,w_*)\ge(w-w_*)^2/2$ whenever $0<w_*\le1$. Integration by parts
in \eqref{eq:regular-state} and $q'=-qa h'(w_*)$ gives the exact gap
\[
 J(t_*)-J(t)=\int_{[0,1]}q\,d\nu+
 \int_0^1 q\left(a H(w,w_*)+(\sqrt c-\sqrt{c_*})^2\right)dx.
\]
Indeed on $[0,S]$, $S<1$, the extra boundary term is
$q(S)(w(S)-w_*(S))$. In the limit it accounts exactly for any final
downward jump from $w(1-)$ to zero. Equivalently integrate over the
completed interval, whose two graphs have common endpoints. The
coefficient $q'$ is integrable at one by the preceding bound on
$|\log w_*|$. All terms thus have the indicated limits. Equality
forces $\nu=0$ and $c=c_*$ almost everywhere. Both graphs then solve the
same initial value problem $w'=a h(w)-c_*$ as long as they are positive.
Local uniqueness on compact positive $w$-intervals gives $w=w_*$
up to every $S<1$, including on flat parts of $f$. This proves the
claim and also uniqueness of the successful shooting parameter.
\end{proof}

\begin{theorem}[A vanishing endpoint]\label{thm:finite-tail-optimum}
Suppose $f\in C^1([0,1))$ is positive and nonincreasing. Normalize
$f(0)=1$ and write $I_k=\{x:2^{-k-1}< f(x)\le2^{-k}\}$ for $k\ge0$.
If $\sum_k\sqrt{|I_k|}<\infty$, the raw-clock action has a unique
maximizer on $[0,1)$, up to zero-action endpoint completion. It is
strictly increasing, is $C^1$ on every compact subinterval, starts at
zero and tends to infinity at one. It solves \eqref{eq:regular-shoot}
in the interior with $w_*=e^{-ft_*}$. This includes the profile class
in \cite[Theorem~3.13 and \S3.4]{BD}, using their rate-band criterion
for square-root LIS growth. When $f$ tends to zero the terminal value
of $w_*$ need not be zero.
\end{theorem}
\begin{proof}
The action of any admissible graph on $I_k\cap[S,1)$ is at most
$2\sqrt{2|I_k\cap[S,1)|}$. Indeed, if $u=2^{-k-1}$,
then $f e^{-ft}\le 2u e^{-ut}$ there. Since the band is an interval
and the clock graph is nondecreasing,
$\int u e^{-ut(x)}t'_{\rm ac}(x)dx\le1$, including in the presence
of vertical jumps. Apply Cauchy--Schwarz in the horizontal coordinate.
The sum of these bounds tends to zero as $S\uparrow1$ by dominated
convergence, uniformly in the graph. Conversely, on each positive-width
band $I_k$ let the clock rise linearly from $2^k$ to $2^{k+1}$.
The band action is at least $(\sqrt2/e)\sqrt{|I_k|}$ since
$f>2^{-k-1}$ and $ft\le2$. Finitely many such trials concatenate
in rate order and can be continued horizontally after the final band.
Thus summability is equivalent to finiteness of the variational value.

Fix $T_j\uparrow1$. The previous shooting and calibration argument on
$[0,T_j]$ gives an optimal pair $w_j,q_j$ with $w_j(T_j)=0$.
Let $C_j$ be its action. Any full graph restricts to a competitor
after completing its right endpoint by a vertical segment. Conversely
the finite optimum can be stopped just before $T_j$ and extended
by a constant clock value, losing arbitrarily little action.
The uniform tail bound therefore gives $C_j\to\sup J$.

The initial values $b_j=q_j(0)$ are bounded above. In fact, while
$w_j\ge1/2$, the second shooting equation gives $q_j'\ge0$, and
$w_j'\ge-b_j^{-2}$. Hence $b_j>\sqrt2$ prevents a hit before one.
They are bounded away from zero by the small-$b$ argument on any fixed
initial subinterval with bounded $a$. Take a convergent subsequence of
$b_j$, with limit $b>0$. The corresponding trajectory cannot reach zero
strictly before one. Around any alleged interior hit one can use a compact
subinterval on which $a$ is bounded and the uniform transverse descent
estimate in Theorem~\ref{thm:regular-optimum}. Nearby initial values
would then also hit before one at times bounded away from one.
Thus $w_j,q_j$ converge locally to a positive pair $w_*,q$ along the
subsequence. The graph $t_*=-\log(w_*)/f$ has positive derivative there.
Local convergence of the actions and the uniform tail bound give
$J(t_*)=\lim C_j$.

For any full optimizer restrict it to $[0,T_j]$ and make its final
downward jump in the state $w$. The nonnegative terms in the finite
calibration identity sum to $C_j-J_{[0,T_j]}(t)\to0$. On any fixed
$[0,S]$ this forces $\nu=0$ and $c=q^{-2}$ almost everywhere by the
local convergence of $q_j$ and $q_j^{-1}$. Uniqueness of the
initial value problem on compact positive-state intervals again
gives $w=w_*$.

Finally the strictly increasing $t_*$ has an extended endpoint limit.
If it were finite and $f(1-)=0$, then $w_*\to1$. Sufficiently near
one, $w_*>3/4$ and $q$ is nondecreasing with a positive lower bound.
For $S$ close enough to one and large $j$ we would have
$w_j(S)>2/3$, and a common positive lower bound on $q_j(S)$.
While $w_j\ge1/2$ its derivative is bounded below uniformly,
preventing the required hit at $T_j$. If $f(1-)>0$ and $t_*$ is
bounded, $w_*$ instead has a positive lower bound $2\delta$ on the
whole interval, for some $0<\delta<1/2$. Here
$\int_0^1 a=\log(f(0)/f(1-))<\infty$. Until $w_j<\delta$,
$q_j\ge b_j\exp[-|1+\log\delta|\int a]$ by its differential
equation. The same lower bound on $w'_j$ gives the contradiction near
one. Thus in both cases $t_*$ diverges.
\end{proof}

\section{The maximizing curve for the ordinary Sukhatme profile}
\label{sec:ordinary-optimum}

Write $L_n$ for the longest increasing subsequence of the Luce permutation
with the label rates $n,n-1,\ldots,1$. Ordering independent exponential
clocks gives its LIS as the longest increasing subsequence of the clock
values in label order. Multiplying all clocks by $n$ leaves that order
unchanged. The limiting raw-clock density is then
$(1-x)e^{-(1-x)t}$, where $x$ is label fraction. The established
first-order law gives $L_n/\sqrt n\to C_{\rm S}$ in probability and in
mean, with
\begin{equation}\label{eq:ordinary-action}
 C_{\rm S}=\sup_t 2\int_0^1
    \sqrt{(1-x)e^{-(1-x)t(x)}t'_{\rm ac}(x)}\,dx .
\end{equation}
Here $t$ ranges over nondecreasing right-continuous clock graphs and
$t'_{\rm ac}$ is the density of the absolutely continuous part of their
derivative. This is the clock formulation of
\href{https://arxiv.org/html/2610.30382v2#S3}{Borga--Dubach, Theorem 3.13 and Lemma 3.14}; their normalization divides the LIS by $2\sqrt n$.
See also \href{https://hexagonmath.org/abs/2612.00080v1}{\emph{Stratified Hammersley Laws for Luce Permutations}, Corollary 11.6}.
One can derive the clock form from the rank form by the change of vertical
coordinate
\[
 y=F(t)=1-\frac{1-e^{-t}}{t},\qquad F(0)=0.
\]
On compact finite-clock intervals the rank density at $(x,F(t))$ is
$(1-x)e^{-(1-x)t}/F'(t)$. Substitution in the action cancels $F'(t)$.
A monotone graph can contain jumps or a singular continuous part. In
a monotone parametrization by horizontal plus vertical displacement,
vertical travel over a Lebesgue-null set of abscissae has horizontal
derivative zero almost everywhere on that part, so contributes zero
mixed action. On the remaining graph the ordinary substitution uses
$t'_{\rm ac}$. Taking increasing compact label and clock cutoffs recovers
\eqref{eq:ordinary-action}. An initial vertical segment and the right
boundary segment needed to end at rank one have zero action.

Set $s=-\log(1-x)$ and define
\[
 v(s)=e^{-s}t(1-e^{-s}),\quad w(s)=e^{-v(s)},\quad
 h(w)=-w\log w\quad(0\le w\le1),\quad h(0)=0.
\]
For every competing graph $w$ is right-continuous, locally of bounded
variation, with initial left value $w(0-)=1$. Its singular derivative is
nonpositive. At smooth points,
$h(w)-w'=w(v+v')=w e^{-2s}t'_{\rm ac}(x)$. The same identity between
absolutely continuous derivatives holds almost everywhere by the BV
chain rule on finite-clock intervals. A jump of $t$ decreases $w$, and
its nonnegative singular continuous derivative has the same sign after
multiplication by the derivative of the decreasing exponential. Hence
for a nonnegative measure $\nu$ singular with respect to $ds$,
\begin{equation}\label{eq:ordinary-state}
 dw=(h(w)-c)\,ds-d\nu,
 \qquad c=h(w)-w'_{\rm ac}\ge0,\qquad
 J(w)=2\int_0^\infty e^{-s/2}\sqrt{c(s)}\,ds .
\end{equation}
The initial downward jump is included in $\nu$. The substitution
$dx=e^{-s}ds$ shows that $J$ equals the action in
\eqref{eq:ordinary-action}. If a completed graph reaches infinite clock
time at a finite abscissa, set $w=0$ thereafter. The measure relation
extends across this point by one-sided limits, or by first stopping at
finite clock times. In particular, it suffices to bound $J$ on the
larger class of $[0,1]$-valued states satisfying
\eqref{eq:ordinary-state}, and to exhibit a clock graph attaining that
bound.

\begin{proposition}\label{prop:ordinary-optimum}
Let $(v_*,z_*)$ be the branch of
\begin{equation}\label{eq:ordinary-ode}
 v'=z-v,\qquad z'=z(v+z-3)
\end{equation}
which starts at $v_*(0)=0$ and approaches $(3/2,3/2)$ through
$v<3/2$, $3/2<z<3-v$. It exists and is unique. The unique maximizing
clock graph, up to parametrization and zero-action endpoint completion,
is
\[
 t_*(x)=\frac{v_*(-\log(1-x))}{1-x},\qquad
 C_{\rm S}=2\sqrt{z_*(0)}.
\]
With $w_*=e^{-v_*}$ and every admissible $w$, the following quantitative
bound holds:
\begin{equation}\label{eq:ordinary-rigidity}
 C_{\rm S}-J(w)\ge\frac1{2\sqrt3}
      \int_0^\infty e^{-s/2}|w(s)-w_*(s)|^2\,ds .
\end{equation}
The maximizing graph has terminal raw time
$t_*(x)\sim 3/[2(1-x)]$, and its rank coordinate satisfies
$1-F(t_*(x))\sim\tfrac23(1-x)$.
\end{proposition}

\begin{proof}
The Jacobian of \eqref{eq:ordinary-ode} at the equilibrium is
$\left(\begin{smallmatrix}-1&1\\3/2&3/2\end{smallmatrix}\right)$,
with eigenvalues $2,-3/2$. The negative eigenspace is tangent to
$z-3/2=-(v-3/2)/2$. The stable manifold theorem yields a unique
smooth local branch approaching the equilibrium from the specified
region. Extend it backward. Inside the region $v'>0$ and $z'<0$.
At $z=3/2$ with $v<3/2$, the backward vector points into $z>3/2$;
at $v+z=3$ it points into $v+z<3$ since the forward derivative of
$v+z$ is $3-2v>0$. Thus the backward extension stays in the region
until $v=0$. It reaches zero in finite time: after any fixed interior
$v_0<3/2$ the forward speed $z-v$ is at least $3/2-v_0$ for
$0\le v\le v_0$, and $(v,z)$ stays in a bounded set. This fixes the
time origin. In particular $0\le v_*<3/2$ and $3/2<z_*<3$ throughout.

Put $c_*=w_*z_*$ and $\lambda=c_*^{-1/2}$. The first equation gives
$w_*'=h(w_*)-c_*$, and $t_*(x)$ is increasing since its derivative is
$e^{2s}z_*(s)>0$. The second equation gives
\[
 (\log c_*)'=2v_*-3=2(h'(w_*)-1/2),\qquad
 q'=-q h'(w_*),\qquad q=e^{-s/2}\lambda.
\]
Both $\lambda$ and its reciprocal are bounded, so $q(s)\to0$. For
$0\le w\le1$ the bound $h''(w)=-1/w\le-1$ in the interior gives by
continuity
\[
 H(w,w_*):=h(w_*)+h'(w_*)(w-w_*)-h(w)\ge\tfrac12(w-w_*)^2.
\]
Also
$2\sqrt{c_*}+\lambda(c-c_*)-2\sqrt c
 =\lambda(\sqrt c-\sqrt{c_*})^2$. Integrate these identities against
the discount, substitute \eqref{eq:ordinary-state}, and integrate
$q\,d(w-w_*)$ by parts on $[0,S]$, using their common left initial
value. For each finite $S$ the candidate action minus the competing
action restricted to this interval is
\begin{align*}
 &q(S)(w(S)-w_*(S))+\int_{[0,S]}q\,d\nu\\
 &\hspace{12mm}+\int_0^S q(s)\left[H(w,w_*)+
             (\sqrt c-\sqrt{c_*})^2\right]ds .
\end{align*}
The endpoint term tends to zero. The identity also bounds the competing
action by a finite quantity before taking $S\to\infty$. Therefore $w_*$
achieves the supremum, and $q\ge e^{-s/2}/\sqrt3$ proves
\eqref{eq:ordinary-rigidity}. Equality forces $w=w_*$ almost everywhere,
and then at every finite $s$ by right continuity. The limits for the raw
and rank coordinates follow from $v_*(s)\to3/2$ and the displayed $F$.

Finally put $\mathcal H=2\sqrt{c_*}+\lambda(h(w_*)-c_*)$.
Differentiation, using $\lambda=1/\sqrt{c_*}$ and the costate identity
above, gives $\mathcal H'=\tfrac12\lambda w_*'$, and hence
$(e^{-s/2}\mathcal H)'=-e^{-s/2}\sqrt{c_*}$. The boundedness of
$\mathcal H$ and $\mathcal H(0)=\sqrt{z_*(0)}$ give the stated formula
for $C_{\rm S}$.
\end{proof}

For numerical orientation, integrate
$dz/dv=z(v+z-3)/(z-v)$ backward from
$(v,z)=(3/2-\varepsilon,3/2+\varepsilon/2)$ to $v=0$ using an adaptive
eighth-order Runge--Kutta method. With $\varepsilon=10^{-5}$ and
$10^{-7}$ this gives $z_*(0)\simeq2.3585899168$ and
$C_{\rm S}\simeq3.0715402760$. The initial data use the tangent to the
stable manifold. These values are numerical approximations.
As a check by action integration, solve simultaneously for the discounted
future action $P$, with
$dP/dv=(P/2-2\sqrt{ze^{-v}})/(z-v)$ and terminal approximation
$P(3/2-\varepsilon)=4\sqrt{(3/2)e^{-3/2}}$. For
$\varepsilon=10^{-7},10^{-9}$ this gives respectively $3.0715402759$
and $3.0715402760$ at $v=0$.

\paragraph{Fixed positive powers.}\label{sec:power-law-coefficient}
Borga and Dubach ask whether their variational maximizer is unique
\href{https://arxiv.org/html/2610.30382v2#S3.SS4.p2.1}{in \S3.4, after Remark 3.15}.
The same calibration identifies the unique maximizing curve and the limiting
LIS coefficient for each power profile $f(x)=(1-x)^\gamma$, $\gamma>0$.
Use $s=-\log(1-x)$, $v=e^{-\gamma s}t$, $w=e^{-v}$ and
$c=\gamma h(w)-w'_{\rm ac}$. The independence-clock action with row density
$(1-x)^\gamma\exp[-(1-x)^\gamma t]$ again equals
$2\int e^{-s/2}\sqrt c\,ds$, with
$dw=(\gamma h(w)-c)ds-d\nu$. This profile is covered by the endpoint
shape theorem cited above. Define $z=c/w$ along the candidate. Its
system and positive equilibrium are
\[
 v'=z-\gamma v,\quad z'=z(z+\gamma v-2\gamma-1),\qquad
 \bar z=\gamma+\tfrac12,\quad \bar v=\bar z/\gamma .
\]
At the equilibrium the linearization has characteristic polynomial
$P(\xi)=\xi^2-\xi/2-2\gamma\bar z$. Its negative eigenvalue lies in
$(-2\gamma,-\gamma)$, by $P(-2\gamma)>0>P(-\gamma)$. The stable slope
$dz/dv=\gamma+\xi$ therefore lies between $-\gamma$ and zero. Its
left branch enters $\bar z<z<2\gamma+1-\gamma v$. The backward vector
points into the region on both boundaries: the forward derivative of $z$
is negative on $z=\bar z$ for $v<\bar v$, and that of $z+\gamma v$ is
$\gamma(z-\gamma v)>0$ on its upper boundary. On $0\le v\le v_0<\bar v$
its forward $v$-speed is at least $\bar z-\gamma v_0>0$. The branch
therefore reaches $v=0$ in finite backward time. Denote the resulting
solution with $v_*(0)=0$ by $(v_*,z_*)$.

Now $(\log c_*)'=2(\gamma h'(w_*)-1/2)$. The preceding BV integration
uses $\gamma h$ in place of $h$, and $c_*\le 2\gamma+1$. It proves
global uniqueness and the same gap inequality with coefficient
$\gamma/(2\sqrt{2\gamma+1})$. The Hamiltonian identity still yields
$C_\gamma=2\sqrt{z_*(0)}$ for the constant multiplying $\sqrt n$.
The maximizing raw clock is $t_*(x)=v_*(s)/(1-x)^\gamma$. In particular
$t_*(x)\sim\bar v/(1-x)^\gamma$. The rank survival integral
$1-F_\gamma(t)=\int_0^1e^{-t u^\gamma}\,du$ is asymptotic to
$\Gamma(1+1/\gamma)t^{-1/\gamma}$ by substitution and monotone
convergence. Consequently
\[
 1-F_\gamma(t_*(x))\sim
   \Gamma(1+1/\gamma)\bar v^{-1/\gamma}(1-x).
\]

\section{The global fluctuation scale for decreasing rates}\label{sec:global-scale}
Let $f$ be a positive nonincreasing $C^1$ function on $[0,1]$, or let
$f(x)=(1-x)^\gamma$ for a fixed $\gamma>0$. Write $L_n$ for the full
LIS at rates $f((i-1)/n)$, $t_*$ for the maximizing clock graph above,
and $2d$ for its variational value. Ordinary Sukhatme weights have
$\gamma=1$ and $2d=C_{\rm S}$, the coefficient in
Proposition~\ref{prop:ordinary-optimum}. Put
\[
 X_n=\frac{L_n-2d\sqrt n}{(nd^2)^{1/6}}.
\]
\begin{theorem}\label{thm:global-scale}
For every finite $p\ge1$, $\sup_n\mathbb E|X_n|^p<\infty$.
Every subsequential weak limit $X$ satisfies
$\mathbb P(X>s)\le\mathbb P(\chi_2>s)$ for all real $s$.
In particular $\operatorname{Var}(L_n)\asymp_f n^{1/3}$ as $n\to\infty$.
\end{theorem}
Thus the random full-array fluctuations have standard deviation of exact
order $n^{1/6}$, including for ordinary Sukhatme weights. Theorem~\ref{thm:global-lis-law} identifies the limiting distribution.

\paragraph{Coordinates defined by the maximizing curve.}
Write $\rho(x,t)=f(x)e^{-f(x)t}$, $T(x)=t_*(x)$, and define
\[
 A(x)=\sqrt{\rho(x,T(x))T'(x)},\qquad
 B(T(x))=\sqrt{\rho(x,T(x))/T'(x)}.
\]
Both integrals $\int_0^1A(x)\,dx$ and $\int_0^\infty B(t)\,dt$
equal $d$. The maps $u=d^{-1}\int_0^x A$, $v=d^{-1}\int_0^t B$
preserve order and send $t=T(x)$ to the diagonal. Their inverses
are denoted by $x(u),t(v)$. Along the optimizer,
\[
 \frac{d}{dt}\log B(t)=-f(T^{-1}(t)).
\]
Indeed $T'>0$ on compact interior intervals. Compactly supported
smooth variations of $T$ preserve monotonicity for small variation
parameters. The Euler--Lagrange equation for $2\sqrt{\rho T'}$ gives
$\frac{d}{dx}B(T(x))=-f(x)A(x)$, which is the asserted derivative.
The regular shooting equations and the power-profile system give the
required interior differentiability. In the new coordinates the density
is $d^2 R(u,v)$, where $R=\rho/(AB)$ equals one on the diagonal, and
\begin{equation}\label{eq:lis-thinning}
 \log R(u,v)=\int_{T(x(u))}^{t(v)}[f(T^{-1}(b))-f(x(u))]\,db\le0.
\end{equation}
The sign follows from monotonicity on either side of the diagonal.

The same majorant bounds the action of every monotone curve passing
through $(u,v)$ by $2d(\sqrt{uv}+\sqrt{(1-u)(1-v)})$, by
Cauchy--Schwarz on the two portions. Its deficit from the optimum is
therefore at least $d(u-v)^2/2$, since the homogeneous deficit divided by $d$
is the sum of $(\sqrt u-\sqrt v)^2$ and
$(\sqrt{1-u}-\sqrt{1-v})^2$.

For $I=[1-2h,1-h]$, $h=2^{-j}$, $j\ge1$, there is a constant $K_f$
independent of $j$ such that
\begin{equation}\label{eq:lis-square-loss}
 0\le1-R(u,v)\le K_f |u-v|^2/h^2,\qquad (u,v)\in I^2 .
\end{equation}
In fact the mixed derivative of $\log R$ equals
$-f'(x(u))x'(u)t'(v)$, and its two first derivatives vanish on
the diagonal. For regular $f$, Theorem~\ref{thm:regular-optimum}
gives $A=q^{-1}\asymp1$, $1-u\asymp1-x$, $w_*\asymp1-x$, and
$T'=1/(f w_* q^2)$. Hence $x'(u)=O(1)$ and $t'(v)=O((1-v)^{-1})$.
For the power profiles put $s=-\log(1-x)$ and use the variables
$v_*(s),z_*(s)$ of the preceding section. They satisfy
$T'=z_*(s)(1-x)^{-\gamma-1}$ and
$A(x)=(1-x)^{-1/2}\sqrt{e^{-v_*(s)}z_*(s)}\asymp(1-x)^{-1/2}$.
Thus $1-x(u)\asymp(1-u)^2$, $x'(u)\asymp1-u$ and
$t'(v)\asymp(1-v)^{-2\gamma-1}$. On $I^2$ the mixed derivative is
$O_f(h^{-2})$ in both cases. Integrating from the diagonal twice
inside $I^2$ gives \eqref{eq:lis-square-loss}.

\paragraph{Independent thinning on a diagonal square.}
Poissonize the iid sample of clocks with mean sample size $m$, and put
$N=md^2$. By \eqref{eq:lis-thinning} it is an independent thinning
of intensity $N$ on the unit square, retaining a point $(u,v)$ with
probability $R(u,v)$. The full homogeneous passage $H$ dominates the
thinned LIS. It has center $2\sqrt N$, scale $N^{1/6}$, and the
Tracy--Widom limit with convergence of moments
\cite{BaikDeiftJohansson1999}.

Take a square $I^2$ as above with $a=Nh^2\ge1$. Let $H_I$ be its
homogeneous LIS and select a longest chain measurably from the
unmarked process. Write $W_I$ for the largest distance $|u-v|/h$
among the selected points, zero for an empty chain. The homogeneous
Poisson passage and transversal bounds give, for every fixed $p\ge1$,
\[
 \|H_I-2\sqrt a\|_p\le C_p a^{1/6},\qquad
 \|W_I\|_p\le C_p a^{-1/6}.
\]
For the first bound one may condition on a Poisson count and use the
uniform-permutation moment theorem; the Poisson change of square-root
center is bounded in every fixed moment norm. For the second,
rescale to unit intensity on a square of side $\sqrt a$ and apply
Hammond and Sarkar \cite[Theorem~2.6]{HS}, taking the integer scaling parameter $k=\lceil\sqrt a\rceil$ and the time $\sqrt a/k$. Their spatial scale there
is $(\sqrt a)^{2/3}$, and their exponential tail integrates to all
fixed moments. Bounded $a$ follows from $W_I\le1$.

If $D_I$ selected points are lost, their conditional mean is at most
$K_f H_I W_I^2$. Conditional independence of the deletion indicators
and expansion of integer factorial moments give
$\mathbb E[D_I^k\mid\text{cloud}]\le C_k(1+(K_f H_I W_I^2)^k)$
for integers $k\ge1$. By H\"older's inequality
$\|H_I W_I^2\|_k\le \|H_I\|_{2k}\|W_I\|_{4k}^2=O_k(a^{1/6})$.
Consequently $\|D_I\|_p=O_{f,p}(a^{1/6})$ for every finite $p$.
Selection before marking is essential to this estimate.

All surviving chains on successive diagonal squares concatenate. Use
all dyadic squares with $Nh^2\ge1$. Their centers $2\sqrt N h$ sum
to $2\sqrt N-O(1)$, since the omitted terminal interval has length
$O(N^{-1/2})$. Minkowski's inequality bounds the total moment error by
$C_{f,p}N^{1/6}\sum_{j\ge1}2^{-j/3}$. This is a lower comparison for
the thinned LIS. Together with $H$ it gives the claimed moment bound
for the Poissonized model and the one-sided Tracy--Widom comparison.

\paragraph{Transfer to the deterministic rows.}
Use an infinite iid sequence and Poisson counts of means
$m_\pm=n\pm\sqrt n\log n$, for sufficiently large $n$. The counts
bracket $n$ except on an event of probability $O_A(n^{-A})$ for every
fixed $A$. On this event's complement monotonicity brackets the
fixed-sample LIS by its two Poissonized versions. Their centers differ
from $2d\sqrt n$ by $O_f(\log n)$, and their scales have ratio tending
to one. The exceptional event contributes $o(1)$ to each normalized
fixed-sample moment since the LIS is at most $n$. The coupling of
Section~\ref{sec:lis-rate-stability} then costs $O_{f,p}(\log(en))$
in $L^p$ for the deterministic rows. This proves tightness, the moment
bounds and the stochastic upper bound for every weak limit.

Finally a finite point mass cannot be stochastically dominated by
$\chi_2$, whose support is unbounded below. Thus every weak limit is
nondegenerate. If $\operatorname{Var}(X_n)$ approached zero along a
subsequence, tightness would give a further weak limit, and uniform
integrability of the squared variables would give it variance zero.
This proves the variance lower bound. The second moment bound gives
the upper bound.\qed

\subsection{A profile-dependent center for arrays tending to equal rates}
\begin{theorem}[Monotone profiles converging uniformly to a constant]
\label{thm:steep-flat}
Let $f=f_n$ be nonincreasing positive continuous profiles with $f(0)=1$
and $\epsilon=1-f(1)\to0$. Let $2d=2d_n$ denote the variational value
of $f_n$. For the LIS $L_n$ of the exact deterministic rows with rates
$f((i-1)/n)$,
\[
 (L_n-2d\sqrt n)/(nd^2)^{1/6}\ \Longrightarrow\ \chi_2 .
\]
Every fixed absolute moment converges.
\end{theorem}
\begin{proof}
We first work with individually $C^1$ profiles. Throughout we take
$n$ large enough that $f\ge1/2$.
Use the regular-profile calibration $A,B,T,u,v$ and $R$ from Section~\ref{sec:global-scale} for each $n$. The raw density is $\rho(x,t)=f(x)e^{-f(x)t}$. Comparing
it with $(1-\epsilon)e^{-t}$ and $e^{-(1-\epsilon)t}$ gives
$\sqrt{1-\epsilon}\le d\le(1-\epsilon)^{-1/2}$ by the separable
variational formula (or Cauchy--Schwarz with the density quantile path).
The identity $(\log B)'=-f(T^{-1}(t))$ gives
\[
 B(t)\le\int_t^\infty B(s)\,ds=d(1-v)\le2B(t).
\]
In particular $B(0)\asymp1$, $t'(v)\le2/(1-v)$ and $t(0)=0$.
The contact identity on the diagonal gives
\[
 A(x)=\frac{f(x)}{B(0)}
  \exp\!\left\{\int_0^{T(x)}[f(T^{-1}(s))-f(x)]\,ds\right\}.
\]
Thus $A\ge c$, $1-u(x)\ge c(1-x)$, and
$A(x)\le C e^{\epsilon T(x)}\le C(1-x)^{-2\epsilon}$,
with absolute constants. The last inequality uses $T(x)=t(u(x))$.
For measurable $0\le g\le1$ with $\int_0^1 g\le b$ we consequently
have $\int_0^1 g A\le C b^{1-2\epsilon}$ by rearrangement, uniformly
for $\epsilon\le1/4$.

\paragraph{Enclosing the exact rows.}
Use $m_\pm=n\pm3\sqrt n\log n$ on separate probability spaces,
$D=10n^{-1/2}\log n$, and extend $f$ by its endpoint values. For
either choice of $m$ use a Poisson process of intensity $m\,dx\,dt\,dz$,
$0\le x\le1$, $t>0$, $0\le z\le e^{-t/2}$. Scan in increasing $x$.
At label $i=1+\#\{\text{previous accepted points}\}$ accept if
$z\le\rho((i-1)/n,t)$. Conditional on all the past, the next waiting
distance has exponential rate $m$, independent of the next score, whose
density is $\rho((i-1)/n,\cdot)$. This follows by independent increments
and thinning while $i$ is fixed, extending the process to $x>1$ when
needed. Induction identifies the counting process $K(x)$ as rate-$m$
Poisson independent of the sequence of exact-row scores.
Except on an event of probability $O_k(n^{-k})$ for every $k$, we have
$\sup_{x\le1}|K(x)-mx|\le2\sqrt n\log n$, by the exponential martingale
maximal inequality. On that event $|(i-1)/n-x|\le D$ at every inspected
point (use the left count), and $K(1)\le n$ for $m_-$, $K(1)\ge n$
for $m_+$. With endpoint arguments clipped as above put
\[
 \ell(x,t)= f(x+D)e^{-f(x-D)t},\qquad
 g(x,t)= f(x-D)e^{-f(x+D)t}.
\]
The points below these deterministic thresholds are Poisson processes
of intensities $m\ell$ and $mg$. At every inspected point on the good
event $\ell\le\rho((i-1)/n,t)\le g$. Therefore the LIS at $m_-\ell$
bounds the exact LIS from below in the first coupling, and the LIS
at $m_+g$ bounds it from above in the second. Each coupling contains
the exact unconditional law for the first $n$ scores.

\paragraph{Upper bound.}
Take $T_n=c_n\log n$, with $c_n=\min(\log\log n,\epsilon^{-1/2})$,
interpreting the second term as infinite when $\epsilon=0$.
Then $c_n\to\infty$, $\epsilon c_n=o(1)$, and the probability of
any candidate above $T_n$ is at most $2m e^{-T_n/2}=O_k(n^{-k})$.
On $0\le x\le1-D$ the upper intensity is bounded above by
\[
 m\,A(x+D)B(t)f(x-D)/f(x+D).
\]
The factor $f(x-D)/f(x+D)-1$ is bounded by $1$, and its integral
is at most $C\epsilon D$ by monotonicity and Fubini. The rearrangement
bound, applied after shifting, shows that the horizontal integral of
this majorant's first factor (without $m$) is at most
$d+O(D^{1-2\epsilon})$. On $1-D<x\le1$ and $t\le T_n$,
$g(x,t)/B(t)\le C e^{\epsilon T_n}=n^{o(1)}$.
The entire truncated cloud is therefore dominated by a separable
Poisson process whose mean can be chosen to be
$N_+=md^2+O(m D^{1-2\epsilon}+mD n^{o(1)})=md^2+n^{1/2+o(1)}$.
Here the horizontal density can be enlarged to attain any larger
prescribed mean. Change each coordinate by its marginal distribution
function to obtain the homogeneous LIS. Its center differs from
$2d\sqrt n$ by $n^{o(1)}=o(n^{1/6})$ and its scale is asymptotic
to $(nd^2)^{1/6}$.

\paragraph{Lower bound.}
Discard points with $x<D$ and write $y=x-D$. Up to $y=1-D$
the remaining intensity is $m c(y)\rho(y,t)$, where
$c(y)= f(y+2D)/f(y)\le1$. Set $N=md^2$,
$u=u(y)$, and $w=\int_0^u c(y(s))\,ds$, where $y(s)$ denotes the
inverse action coordinate. The domain in $w$ runs to $w_e$.
The resulting process thins a homogeneous process of intensity $N$
on $[0,w_e]\times[0,1]$ by the probabilities $R(u(w),v)$. Since
$\int_0^1(1-c)\,dy\le C\epsilon D$, rearrangement gives
\[
 0\le u(w)-w\le\eta,\qquad 1-w_e\le\eta,\qquad
 \eta=C D^{1-2\epsilon}=n^{-1/2+o(1)} .
\]
The second estimate includes the discarded interval $1-D<y<1$.
Extend the homogeneous process to the full unit square and call its
LIS $H$. Write $L_-$ for the restricted, thinned LIS just constructed;
then $H\ge L_-$.

Let $\mu=-d(f\circ y)$ in action coordinates, with total mass
$\epsilon$. By the contact identity for $\log R$, whenever $u,v$ and
all intermediate values are $\le1-h/2$,
\[
 1-R(u,v)\le -\log R(u,v)
       \le(4/h)|u-v|\,\mu([u\wedge v,u\vee v]).
\]
Consider diagonal intervals $I=[1-2h,1-h]$ of width $h\ge n^{-2/5}$
inside the unit square; $h$ can be any of the successive dyadic widths
after reserving an initial square. Then $1-h\le w_e$, $u(w)\le1-h/2$
for $w\in I$. Put $a=Nh^2$ and $r=ha^{-1/6}$.
Uniformly for these $h$, $\eta=o(r)$, since
$r=N^{-1/6}h^{2/3}\gg n^{-1/2+o(1)}$.
On an unmarked longest chain let $W=\max |w-v|/h$.
The homogeneous transversal estimate gives
$\|hW/r\|_p\le C_p$ for every fixed $p$. Put $S=hW+\eta$.
For a given $s$ charged by $\mu([u(w)\wedge v,u(w)\vee v])$ both
$|w-s|$ and $|v-s|$ are at most $2S$. Therefore the conditional expected
number $M_I$ of points deleted from this chain satisfies
\[
 M_I\le (4/h)\int S H_{I,s}(2S)\,d\mu(s),
\]
where $H_{I,s}(b)$ is the homogeneous LIS in the intersection
$I^2\cap[s-b,s+b]^2$. For deterministic $b$, the homogeneous
moment estimate gives $\|H_{I,s}(b)\|_q
\le C_q(1+\sqrt N b)$, uniformly in $s,I$.
To handle the random $S$, split $S\le r$ and $2^{j-1}r<S\le2^j r$,
$j\ge1$. The latter event has probability $O_k(2^{-jk})$ for each $k$.
H\"older's inequality gives
\[
 \|S H_{I,s}(2S)/h\|_p
 \le C_p\sum_{j\ge0}\frac{2^j r}{h}
 (1+\sqrt N 2^j r)2^{-j k/(2p)}
 \le C_p a^{1/6}
\]
using $k>6p$. Minkowski now gives $\|M_I\|_p\le C_p\epsilon a^{1/6}$.
The independent marking bound gives an $L^p$ norm
$O_p(1+\epsilon a^{1/6})$ for the deletion count, and its expectation
is at most $C\epsilon a^{1/6}$. On the initial square $[0,1-\delta]^2$
with fixed $0<\delta<1/2$, the same proof uses $4/\delta$ for the
clock derivative and the width $1-\delta$ for its transversal scale;
hence its mean loss is $O(\epsilon N^{1/6}/\delta)$.

Concatenate the first surviving chain with the chains in terminal
squares of widths $h=\delta2^{-j}$, $j\ge1$, stopping at the last
$h\ge n^{-2/5}$. Their omitted homogeneous centers sum to
$O(\sqrt N n^{-2/5})=o(N^{1/6})$. The homogeneous moment errors in the
terminal squares sum to $O_p(N^{1/6}\delta^{1/3})$, with constants
depending only on $p$. The extra additive constants from marking
sum to $O(\log n)$. In particular $(L_--2\sqrt N)/N^{1/6}$ is bounded
in every finite moment norm, taking any fixed $\delta$. Comparing the
first-square homogeneous mean with that of $H$ by the homogeneous
moment limit gives
\[
 \limsup_n N^{-1/6}\mathbb E(H-L_-)
 \le |\mathbb E\chi_2|\,[1-(1-\delta)^{1/3}]
      +C\delta^{1/3}.
\]
Letting $\delta\downarrow0$ proves the required homogeneous edge
limit for this lower bound. The two couplings squeeze the exact-row
law, since both normalizations are asymptotically equivalent.
For moment bounds bracket the positive and negative normalized parts
separately; on the exceptional events use the deterministic bound
$L_n\le n$. Uniform bounds in larger moments give convergence of
each fixed absolute moment.

For continuous $f_n$, choose positive smooth monotone approximants
with log-rates within $e^{-n}$ uniformly, normalizing both profiles
at zero. Such approximants follow by extending each profile constantly
past the endpoints and mollifying its logarithm to sufficiently high
accuracy. Independent maximal couplings of the $n$ exponential scores
fail with probability $O(ne^{-n})$, since their rowwise common
subdensity has mass at least $e^{-e^{-n}}$. Their variational values
also agree to relative error $O(e^{-n})$: if $|\log(g/f)|\le b$,
then $e^{-2b}\rho_{e^{b}f}(x,t)\le\rho_g(x,t)
\le e^{2b}\rho_{e^{-b}f}(x,t)$, and constant rescaling of all
rates leaves the variational value unchanged by a clock change.
Thus the centering and moment conclusions transfer.
\end{proof}

\begin{corollary}\label{cor:lis-monotone-array-shape}
For any positive nonincreasing triangular array with
$\lambda_{n,n}/\lambda_{n,1}\to1$, take the piecewise constant
profile equal to $\lambda_{n,i}/\lambda_{n,1}$ on
$[(i-1)/n,i/n)$. With $2d_n$ its variational value, the conclusion
of Theorem~\ref{thm:steep-flat} holds for the array.
\end{corollary}
\begin{proof}
Choose the value at one equal to the last cell value. Smooth each
interior jump in an interval immediately to its left, using monotone
interpolation on disjoint intervals of total length at most $e^{-n}$.
This preserves every sampled grid value. For large $n$ both profiles
take values in $[1/2,1]$, so their densities are at most $e^{-t/2}$.
On any increasing path, Cauchy--Schwarz bounds the action on the
altered intervals by $2(e^{-n}\int_0^\infty e^{-t/2}\,dt)^{1/2}$:
in a monotone parametrization the horizontal mass on those intervals
is at most $e^{-n}$ and the weighted vertical mass is at most the
displayed integral. Thus the two suprema differ by $O(e^{-n/2})$,
negligible after multiplication by $\sqrt n$. Apply
Theorem~\ref{thm:steep-flat} to the interpolated profiles.
\end{proof}

\section{Truncating or resampling the slow rows}\label{sec:ordinary-resample}
Let $P_{n,m}$ be the LIS of the first $n-m$ clocks, let $R_m$ be the
LIS of the last $m$, and let $\mathcal F_{n-m}$ contain the first
$n-m$ clocks. The suffix has exactly the $m$-row Sukhatme law and is
independent of $\mathcal F_{n-m}$. Its dyadic rate comparability is at
most two, so $\|R_m\|_p\le C_p\sqrt m$ for each fixed finite $p\ge1$
by \href{https://hexagonmath.org/abs/2612.00080v1}{the dyadic corner-chain estimate, Lemma 11.2}.
Deterministically $P_{n,m}\le L_n\le P_{n,m}+R_m$. Thus for
$m=o(n^{1/3})$ the error in deleting these rows, divided by $n^{1/6}$,
tends to zero in $L^p$, also after subtracting the respective means.

\begin{proposition}\label{prop:ordinary-resampling}
One has $\operatorname{Var}(L_n\mid\mathcal F_{n-m})\le\mathbb E R_m$
almost surely. Let $\widetilde L_n$ be obtained by independently
resampling the last $m$ clocks while preserving the first $n-m$. Then
\[
 \|L_n-\mathbb E[L_n\mid\mathcal F_{n-m}]\|_2\le C m^{1/4},
 \qquad \|L_n-\widetilde L_n\|_2\le \sqrt2 C m^{1/4}.
\]
In particular the two errors are $o(n^{1/6})$ if $m=o(n^{2/3})$.
\end{proposition}
\begin{proof}
For a suffix index $i$, let $L_n^{(-i)}$ be the LIS after omitting this
index. Its decrement is zero or one. If it is one, $i$ appears in every
longest chain. Choosing any longest chain shows that the number of such
suffix indices is at most $R_m$. Conditional variance tensorization for
the independent suffix clocks, and the minimizing property of conditional
expectation in each one-coordinate variance, give
\[
 \operatorname{Var}(L_n\mid\mathcal F_{n-m})
 \le \sum_{i>n-m}\mathbb E[(L_n-L_n^{(-i)})^2\mid\mathcal F_{n-m}]
 \le \mathbb E[R_m\mid\mathcal F_{n-m}]=\mathbb E R_m.
\]
The two resampled full lengths are conditionally iid, so the conditional
mean square of their difference is twice the conditional variance.
\end{proof}
The conditional expectation in this proposition retains the effect of
the slow rows on the best continuation of each prefix chain.

\subsection{A deterministic continuation cost for the slow rows}
\label{sec:slow-continuation}
Throughout this section the clocks of terminal depth $a$ have rate $a$.
Write $L_n$ for the ordinary Sukhatme LIS. Fix $1\le m<n$ and a raw
clock threshold $t\ge0$. Let $P_{n,m}(t)$ count the longest increasing
chain in the first $n-m$ rows among clocks at most $t$, and let $S_m(t)$
count the longest increasing chain in the final $m$ rows among clocks
strictly greater than $t$. Put $\mu_m(t)=\mathbb E S_m(t)$. To sample $S_m(t)$, row $a\le m$ is retained independently
with probability $e^{-at}$, and the conditional excesses over $t$ are
fresh independent exponentials of rates $a$. This is a deterministic
one-variable terminal cost, computable, for instance, from a finite
sum over retained subsets and their Luce rank orders.

\begin{proposition}\label{prop:slow-terminal-cost}
For each fixed $1\le p<\infty$,
\[
 \left\|L_n-\sup_{t\ge0}\{P_{n,m}(t)+\mu_m(t)\}\right\|_p
 \le C_p\{m^{1/4}\sqrt{\log(2+m)}+\log(2+m)\}.
\]
In particular the replacement costs $o(n^{1/6})$ whenever
$m=o(n^{2/3}/(\log(2+n))^2)$. It also has this property after
subtracting the respective expectations.
\end{proposition}
\begin{proof}
There is an exact concatenation identity
$L_n=\sup_t(P_{n,m}(t)+S_m(t))$. Split any longest chain at its last
prefix clock (use $t=0$ if its prefix is empty); conversely, each
eligible prefix chain concatenates with each eligible suffix chain.
Thus the error is at most $\sup_t|S_m(t)-\mu_m(t)|$.

For each $t$ the LIS of retained independent clocks is self-bounding. In fact, deleting one row decreases it by zero or one, and each row
whose deletion decreases it appears in every longest chain, giving a
sum of decrements at most $S_m(t)$. The standard self-bounding
Bernstein inequality \cite[Chapter~6]{BLM} gives
\[
 \mathbb P\{|S_m(t)-\mu_m(t)|>z\}
 \le 2\exp\{-c z^2/(\mu_m(t)+z)\},\qquad z>0.
\]
The bound $\mu_m(t)\le\mu_m(0)\le C\sqrt m$ follows from the dyadic
corner-chain estimate of the stratified Hammersley paper (Lemma 11.2).
The nonincreasing function $\mu_m(t)$ is continuous by the finite
independent-clock construction and dominated convergence, with value
zero at infinity. Choose a deterministic grid, including zero and
infinity, so the change in $\mu_m$ between consecutive grid points is
at most one, using at most $2+\lceil\mu_m(0)\rceil$ points. Monotonicity
of $S_m$ now bounds its uniform centered error by one plus the maximum
of its absolute centered grid errors. A union bound and integration of
the displayed Bernstein tail give the claimed norm bound.
\end{proof}

\section{Tracy--Widom fluctuations in a moving clock rectangle}
\label{sec:ordinary-box}
Consider a deterministic ordered set of rows with independent exponential
clocks of rates $\lambda_i>0$, and retain the clocks falling in a
deterministic slab $[t,t+d]$, $t\ge0$, $d>0$. Write $L_{\rm box}$ for
the longest increasing subsequence of the retained clocks in row order.
Take a deterministic reference rate $\lambda_*>0$ and set
\[
 M=\sum_i e^{-\lambda_i t}(1-e^{-\lambda_i d}),\qquad
 \varepsilon=d\max_i|\lambda_i-\lambda_*| .
\]
All data may vary along the sequence of experiments.

\begin{proposition}\label{prop:ordinary-box-tw}
If $M\to\infty$ and $\varepsilon M^{1/3}\to0$, then
\[
 (L_{\rm box}-2\sqrt M)/M^{1/6}\ \Longrightarrow\ \chi_2,
\]
where $\chi_2$ has the GUE Tracy--Widom law. Under the stronger condition
$\varepsilon\sqrt M\to0$, the joint law of the retained row set and its
relative permutation is within $o(1)$ in total variation of the same set
with a conditionally uniform permutation.
\end{proposition}

\begin{proof}
The retained row indicators are independent, with expected count $M$.
Write $K$ for their sum. Since
$\operatorname{Var}K\le M$, the event $|K-M|\le M^{7/12}$ has probability
tending to one. Conditional on the retained row set, its excess heights
over $t$ are independent, with densities proportional to $e^{-au}$ on
$[0,d]$ for each retained rate $a=\lambda_i$. Let $g$ denote the normalized
density at rate $\lambda_*$. If $f_a$ is the normalized density at rate
$a$, then
\[
 e^{-\varepsilon}\le f_a(u)/g(u)\le e^{\varepsilon}.
\]
Indeed the unnormalized tilt $e^{-(a-\lambda_*)u}$ has largest-to-smallest
ratio at most $e^\varepsilon$ on the slab.

For the lower comparison, independently retain each of the $K$ excess
heights a second time with probability $e^{-\varepsilon}g(u)/f_a(u)$.
Conditioned on the first set, the second indicators are independent
Bernoulli of mean $e^{-\varepsilon}$. Given both sets, their heights
are iid with density $g$. For the upper comparison, generate all $K$
heights in sequence from one iid stream of $g$ proposals, accepting a
proposal for row $a$ with probability $e^{-\varepsilon}f_a(u)/g(u)$
and continuing to the next row after its first acceptance. The numbers
of proposals for successive rows are independent geometrics on the
positive integers with parameter $e^{-\varepsilon}$. The accepted word
has the required conditional law and is a subsequence of the proposal
stream. No conditioning on the total proposal count is used to assert
that the stream itself is iid.

For explicit deterministic horizons put
\[
 r_M=\left\lceil 5M(e^{\varepsilon}-1)+5M^{7/12}\right\rceil,
 \quad k_-=\lfloor M-r_M\rfloor,\quad k_+=\lceil M+r_M\rceil .
\]
For large $n$, $r_M=o(M^{2/3})$ and $k_->0$. Uniformly over first sets
with $|K-M|\le M^{7/12}$, the second count is at least $k_-$ and the
upper construction uses at most $k_+$ proposals, each with probability
$1-o(1)$. This follows from their means $K e^{-\varepsilon}$ and
$K e^{\varepsilon}$ and their variances $O(M)$ by Chebyshev. On success
the lower first $k_-$ retained observations or the first $k_+$ upper
proposals give the corresponding LIS inequalities. In the lower
construction the retained iid values can be extended with fresh iid
values if fewer than $k_-$ are present. In either construction the
bounded failure probability adds $o(1)$ to the distribution-function
comparison. The two bounding LIS variables have the uniform permutation
laws on $k_-$ and $k_+$ letters. Since $k_\pm=M+o(M^{2/3})$, their
centers $2\sqrt{k_\pm}$ differ from $2\sqrt M$ by $o(M^{1/6})$, and
their scales are equivalent to $M^{1/6}$. The uniform LIS theorem of
\href{https://arxiv.org/abs/math/9810105}{Baik, Deift and Johansson}
gives the claimed limit by squeezing.

For the total-variation estimate, write $G(a)=\log\int_0^d e^{-au}du$.
Then $G''(a)$ is the variance of a variable in $[0,d]$, hence is at
most $d^2/4$. Taylor's formula gives
$D(f_a\Vert g)\le(a-\lambda_*)^2d^2/8$. Add the relative entropies given the
retained row set and average: the joint relative entropy to the same
sets with conditionally iid $g$ heights is at most $M\varepsilon^2/8$.
Pinsker's inequality and mapping heights to their ranks bound the joint
total variation by $\varepsilon\sqrt M/4$.
\end{proof}

\paragraph{Ordinary Sukhatme rectangles.}
Use unscaled clocks of rates $a=n+1-i$. Fix $\alpha\ge0$ and $\beta>0$.
For $h\to\infty$, take rows with terminal depths $h,\ldots,h+m-1$,
$h+m-1\le n$, and choose
\[
 t=\alpha/h,\qquad d=\beta m/h^2,\qquad
 M=\sum_{a=h}^{h+m-1}e^{-at}(1-e^{-ad}).
\]
If $h^{1/2}=o(m)$ and $m=o(h)$, then $M\sim\beta e^{-\alpha}m^2/h$,
since $a/h=1+O(m/h)$ and $ad=O(m/h)$. At reference rate $h$,
$\varepsilon\le md=\beta m^2/h^2$. Thus for $m=o(h^{7/8})$ the scalar
Tracy--Widom conclusion holds, and for $m=o(h^{5/6})$ the full relative
permutation comparison holds, in both cases with $h^{1/2}=o(m)$.
The scalar centering uses the exact $M$. When $h=o(n)$ the slow-end
optimizer has unscaled clock height asymptotic to $(3/2)/h$, explaining
the location and time scale of these rectangles.

\paragraph{Interior rectangles of a Lipschitz profile.}
Let $\lambda_i=f(i/n)$ for a profile positive and Lipschitz near an
interior point $x_0$. Take the $m$ successive rows starting at
$i_0=\lfloor nx_0\rfloor$ and the slab $[t_0,t_0+\beta m/n]$ for fixed
$t_0\ge0$, $\beta>0$. When $\sqrt n=o(m)$ and $m=o(n)$,
\[
 M\sim\beta f(x_0)e^{-t_0 f(x_0)}m^2/n,
 \qquad \varepsilon=O(m^2/n^2)
\]
at reference rate $f(i_0/n)$. The scalar law therefore holds up to
$m=o(n^{7/8})$, and the full permutation comparison up to $m=o(n^{5/6})$.

The rectangle law concerns the LIS of points retained in that rectangle.
The following sections identify the joint passage limit needed to optimize over all paths.

\section{Critical homogeneous thinning under the same Poisson coupling}
\label{sec:scalar-critical-thinning}

Give the points of a planar Poisson process of intensity $N$ independent
uniform $[0,1]$ marks. For $a\ge0$ retain the points whose mark is at
most $r_N(a)=1-aN^{-1/3}$, for $N$ sufficiently large that the latter
is nonnegative. Let $H_N^a(P,Q)$ be their increasing passage length
between two ordered physical endpoints. Use the space--time coordinates
\[
 P_N(\xi,s)=(s+2N^{-1/6}\xi,s),\qquad
 h_N(p,q)=2\sqrt N(t-s)+2N^{1/3}(\eta-\xi)
\]
for $p=(\xi,s),q=(\eta,t)$ with $s<t$, and define the centered
field
\[
 K_N^a(p,q)=
 \frac{H_N^a(P_N(p),P_N(q))-\sqrt{r_N(a)}\,h_N(p,q)}{N^{1/6}} .
\]
Every compact set of such space--time endpoint pairs becomes physically
ordered for all sufficiently large $N$.

The black-noise theorem of Himwich and Parekh \cite{HP} treats independence
from microscopic driving noise. The coupling below compares the two
macroscopic passage fields after thinning the same points. Dauvergne
and Zhang \cite{DZKPZ} characterize the directed landscape by independent
increments and KPZ fixed point marginals and use replacement of time slabs in their comparison argument \cite[\S1.3]{DZKPZ}. Here a deterministic bound
proportional to slab duration identifies two coupled landscape copies.

\begin{theorem}\label{thm:critical-thinning-coupling}
For every finite $A$ and compact set $C\subset
\{(\xi,s;\eta,t):s<t\}$, the original marked Poisson coupling
satisfies
\[
 \sup_{0\le a\le A}\sup_{(p,q)\in C}
           |K_N^a(p,q)-K_N^0(p,q)|\ \xrightarrow{\mathbb P}\ 0.
\]
The displayed supremum also converges to zero in every finite moment
norm. In particular, all these centered fields share the same
directed landscape limit. The assertion also holds with physical coordinates
$(s+N^{-1/6}\xi,s-N^{-1/6}\xi)$ and tangent $2\sqrt N(t-s)$.
\end{theorem}

\begin{proof}
The planar Poisson convergence theorem of
Dauvergne and Vir\'ag \cite[Corollary~13.6 and Theorem~13.8(3)]{DV}
gives compact convergence in law to the directed landscape
$\mathcal L$ for $K_N^0$. Indeed rescaling the physical plane by
$\sqrt N$ gives intensity one, longitudinal unit $\sqrt N$,
spatial unit $2N^{1/3}$ and height unit $N^{1/6}$. For fixed $a$,
write $r=r_N(a)$. In distribution $K_N^a$ is the standard field at
intensity $rN$, evaluated at spatial coordinates
$r^{1/6}\xi,r^{1/6}\eta$ and multiplied by $r^{1/6}$. This follows
by substitution in both the coordinate map and tangent. Consequently
it has the same marginal compact limit.

Take any subsequential joint limit $(\mathcal L_0,\mathcal L_a)$ for
fixed $a$. Marginal compact tightness gives joint subsequential
tightness, equivalently one may extract on a countable dense set and
use marginal stochastic equicontinuity. Both limit metrics are
continuous directed landscapes. For deterministic disjoint time slabs
their paired restrictions are independent: in the chosen coordinates
physical second coordinate is time, so these restrictions depend on
disjoint restrictions of the marked Poisson process. Common
deterministic boundary lines carry no points almost surely. Independence
passes to finite-dimensional laws and then to the continuous restricted
fields by countable generation.

For a fixed endpoint pair take one measurable longest chain of the
unmarked process. Conditional on that process the number $D$ of its
deleted points has binomial law with parameters
$H_N^0(P_N(p),P_N(q))$ and $aN^{-1/3}$. On retaining the rest of that
chain,
\[
 0\le H_N^0(P_N(p),P_N(q))-H_N^a(P_N(p),P_N(q))\le D .
\]
The homogeneous limit gives $H_N^0/\sqrt N\to2(t-s)$ in probability.
The conditional binomial variance therefore gives
$D/N^{1/6}\to2a(t-s)$ in probability. One may apply conditional
Chebyshev on $\{H_N^0\le C\sqrt N\}$ before letting $C$ increase.
Meanwhile $(1-\sqrt r)h_N/N^{1/6}\to a(t-s)$. Subtracting the
tangents with this sign gives almost surely in the limit
\begin{equation}\label{eq:scalar-slab-bound}
 |\mathcal L_0(p,q)-\mathcal L_a(p,q)|\le a(t-s)
 \qquad(s<t).
\end{equation}
First take the countable intersection over rational endpoints and then
use continuity. In particular, the bound holds for all spatial
crossings, with no spatial cutoff.

We prove that the limited difference in
\eqref{eq:scalar-slab-bound} vanishes. Fix $p,q$ and write
$H=\mathcal L_0(p,q)$, $H'=\mathcal L_a(p,q)$. Divide $[s,t]$ into
$2^m$ equal temporal slabs, each of length $\delta$. Form $H_i$ by
metric composition, using $\mathcal L_a$ on the first $i$ slabs
and $\mathcal L_0$ on the others, so $H_0=H$ and $H_{2^m}=H'$.
The composition takes the supremum over all spatial crossings at the
cuts. Each $H_i$ has exactly the law of $H$: the chosen slabs are
independent and have their usual directed landscape laws. The
supremum is measurable by continuity and countable dense crossings.
By \eqref{eq:scalar-slab-bound},
$|H_i-H_{i-1}|\le a\delta$. Let $\mathcal G_{m,i}$ be the sigma
field generated by both landscapes restricted to every slab other
than $i$, including all their subintervals. Conditional on this field,
replacing the $i$th slab leaves the conditional mean unchanged because
the replacement has the same marginal law and the pair is independent
of the other slabs. Hence the integrable difference $H_i-H_{i-1}$
has conditional mean zero and
\[
 |\mathbb E[H(H-H')]|
 \le a\sum_i\delta\,
    \mathbb E|H-\mathbb E[H\mid\mathcal G_{m,i}]| .
\]

Here the right side tends to zero. For clarity, fix $v\in(s,t)$
outside the countable set of dyadic division times and let $i_m(v)$
index its containing slab. The sigma fields
$\mathcal G_{m,i_m(v)}$ increase with $m$, up to completion: every
metric internal to a previously revealed slab can be reconstructed
from its revealed children by metric composition at the intervening
time. Their union determines $H$. Indeed at any rational crossing
$z$, the values $\mathcal L_0(p;(z,v))$ and
$\mathcal L_0((z,v);q)$ are limits of values with respective terminal
times approaching $v$ from below and initial times approaching $v$
from above. Each approximating value with deterministic time bounded
away from $v$ can be reconstructed from revealed subslabs at
sufficient depth. Continuity gives the limits, and metric composition
at $v$ followed by a supremum over rational $z$ recovers $H$.
The upward martingale convergence theorem therefore gives
$\mathbb E|H-\mathbb E[H\mid\mathcal G_{m,i_m(v)}]|\to0$.
These expectations are bounded by $2\mathbb E|H|$. Integrating
over $v$ proves the assertion by dominated convergence.

Thus $\mathbb E[H H']=\mathbb E[H^2]$. The identical finite second
moments of the two passage values imply $H=H'$ almost surely.
Countably many endpoint pairs and continuity identify the entire
two fields almost surely. As this applies to every subsequential
joint limit, the two original fields differ by $o_{\mathbb P}(1)$
uniformly on any fixed compact set for fixed $a$.

Finally, apply the fixed-parameter conclusion at the points of a
finite mesh in $[0,A]$. Between two consecutive mesh points use
nesting of the uncentered lengths. On $C$ the normalized tangents
$\sqrt{r_N(a)}h_N/N^{1/6}$ differ by at most a constant times the
mesh width, uniformly for large $N$, by differentiation in $a$.
Let the mesh width tend to zero. Raw nesting between $a=0,A$ also
bounds this supremum by the two endpoint fields' absolute compact
suprema plus a constant depending on $A,C$. The compact exponential
upper and lower tails in (13.7) of Dauvergne--Vir\'ag bound every
fixed moment of this majorant, giving the stated moment convergence.
The symmetric coordinate map equals
$P_N(\xi,s-N^{-1/6}\xi)$ exactly. This changes time arguments by
$o(1)$ on compacts and cancels the spatial term of $h_N$ exactly, so
the compact coupling statement transfers to those coordinates.
\end{proof}

\section{A continuum limit in action coordinates}\label{sec:lis-continuum}
Quadratic potentials also arise in time-inhomogeneous KPZ equations
and finite-temperature polymer models studied by Barraquand, Le Doussal
and Rosso \cite{BLR}. Here the potential comes from a second derivative
of a planar Poisson intensity along its optimizing curve, and the
limiting objective is a directed-landscape path length.
Let $R=R_N$ on $[0,T]^2$ satisfy $0\le R\le1$ and assume, uniformly for
bounded $w$ and admissible arguments, that
\begin{equation}\label{eq:lis-cont-potential}
 N^{1/3}[1-R(s+N^{-1/6}w,s-N^{-1/6}w)]
       \longrightarrow V(s,w)=4c(s)w^2
\end{equation}
for a continuous nonnegative $c$. More generally the proof works
for any continuous $V\ge0$ in this local-uniform limit. Points
$(w,s)$ denote physical coordinates $(s+N^{-1/6}w,s-N^{-1/6}w)$.
For a Poisson process of intensity $NR(u,v)\,du\,dv$ define its
directed passage field by
\[
 D_N(A,B)=N^{-1/6}\{H_N(A,B)-2\sqrt N\,(t-s)\},
       \qquad A=(x,s),\quad B=(y,t),\quad s<t.
\]
Here $H_N$ is the increasing path length in the physical rectangle,
with the initial endpoint excluded. Endpoints are admissible if their
physical coordinates lie in the square. The directed landscape
$\mathcal L$ uses the convention $\mathcal L(0,0;z,1)
\overset d=\mathcal A_2(z)-z^2$. For a continuous path $\pi$
from $A$ to $B$, write
\[
 |\pi|_{\mathcal L}=\inf_{\mathcal P}
       \sum_{j}\mathcal L(\pi(s_{j-1}),s_{j-1};\pi(s_j),s_j)
\]
over finite partitions of $[s,t]$. The result is unchanged on using
only nested dyadic refinements, by continuity for positive time gaps
and the reverse triangle inequality.

\begin{theorem}\label{thm:lis-cont-potential}
For a Poisson cloud of the indicated intensity, the joint limiting field is
\[
 D_V(A,B)=\max_{\pi:A\to B}\left\{
     |\pi|_{\mathcal L}-\int_s^t V(u,\pi(u))\,du\right\}.
\]
Convergence holds compactly in distribution for endpoints separated
in time. At the edges $0,T$ only admissible prelimit endpoints are
compared. The limiting field is continuous on $s<t$.
\end{theorem}

\paragraph{Coupling the scalar fields.}
Use the points and marks of Theorem~\ref{thm:critical-thinning-coupling},
retaining marks $U\le R$ in the actual cloud. Write $D_N^a$ for passage
under retention $U\le1-aN^{-1/3}$, now with the common unthinned
tangent subtracted. Jointly for countably many fixed rational $a\ge0$,
and uniformly on each compact set of separated endpoints,
\begin{equation}\label{eq:lis-scalar-joint}
 D_N^a(A,B)\ \Longrightarrow\ \mathcal L(A,B)-a(t-s).
\end{equation}
The same landscape occurs for every $a$. The unthinned field can be
included in its full graph topology by joint tightness and the scalar
coupling theorem. In these symmetric coordinates the horizontal
coordinate shear of \cite[Corollary~13.6]{DV} changes the landscape
time at $(w,s)$ to $s-N^{-1/6}w$, which tends uniformly to $s$ on
bounded sets. The linear center is unchanged.

\paragraph{Compactness of all nearly optimal polygons.}
Realize the preceding joint convergence along a subsequence on one
probability space. One may retain the marked point configurations by
sampling their regular conditional laws given the countable family of
fields. All comparisons then hold pointwise. In particular for any
$P_N\to P,\ Q_N\to Q$ with $P\ne Q$,
\begin{equation}\label{eq:lis-cont-hypo}
 \limsup_N D_N^0(P_N,Q_N)\le\mathcal L(P,Q).
\end{equation}
This follows from hypograph convergence after the near-identity
coordinate shear above, including when $P,Q$ have the same time and
different spatial coordinates, in which case the right side is
$-\infty$. Endpoints of an increasing chain are joined by straight
segments between successive vertices. Symmetric time is strictly
increasing on nontrivial segments, so the resulting polygon is a
continuous spatial graph.

Fix any compact set of separated endpoint pairs and a finite $K$.
All unthinned polygons between these endpoints with normalized weight
at least $-K$ are asymptotically uniformly bounded and equicontinuous
(in the usual sense that first $N\to\infty$, then the time increment
tends to zero). To prove confinement, if a polygon visits $C=(\pm M,u)$,
then its total weight is bounded above by
$D_N^0(A_N,C)+D_N^0(C,B_N)$ by splitting at $C$. Use rational or
integer $M$ larger than all endpoint spatial coordinates. On taking
subsequential limits of the times and endpoints, both pairs of points
are distinct, so \eqref{eq:lis-cont-hypo} applies. By
\cite[Corollary~10.7 and Lemma~10.8]{DOV}, the supremum over the
compact endpoints and all intermediate times of
$\mathcal L(A,C)+\mathcal L(C,B)$ tends to $-\infty$ as $M\to\infty$.
Thus no sufficiently large fixed $M$ can be crossed in the limit.

Within this bounded strip, failure of equicontinuity would give
two successive-in-time points $C_N,E_N$ whose limiting times agree but
whose limiting positions differ. If this common time is strictly
between the limiting endpoint times, split the total weight into
three pieces:
\[
 -K\le D_N^0(A_N,C_N)+D_N^0(C_N,E_N)+D_N^0(E_N,B_N).
\]
By \eqref{eq:lis-cont-hypo} the middle term tends to $-\infty$, with
the others bounded above. If the common time is the initial or final
endpoint time, split instead into two pieces at whichever of $C_N,E_N$
has limiting position different from that endpoint. This again
contradicts the lower bound. The same argument applies directly to
landscape paths of length at least $-K$. It also applies to concatenated
polygons from different scalar clouds whenever the sum of their scalar
weights is at least $-K$: the unthinned cloud contains every selected
point. The compactness constants do not depend on the number or choice
of slabs in such a concatenation.

\paragraph{Lower approximation.}
Throughout this argument the mesh is fixed while $N\to\infty$.
Consider any admissible endpoints $A_N\to A,\ B_N\to B$ with $s<t$,
and fix any continuous path $\pi$ between $A$ and $B$ with finite
landscape length. Put a mesh of size $h$ on $[s,t]$, using nested
refinements. Keep the interior mesh times $s_j$ and the sites
$(\pi(s_j),s_j)$ fixed, and replace the first and last sites by
$A_N,B_N$. Write $M=2+\|\pi\|_\infty$. On the strip $|w|\le M$,
let $B$ be a finite bound on the potential and on the prelimit scaled
thresholds $N^{1/3}(1-R)$ for large $N$ (in bounds involving this
constant, $B$ denotes a number rather than the terminal site).
Choose a spatial buffer $0<\delta<1/4$ and a rational rounding
mesh $\epsilon>0$. For each time cell choose a scalar level by
rounding upward the supremum of $V$ on the cell enlarged by
time $h$ and within distance $2\delta$ of $\pi(s_{j-1})$, and
then adding $\epsilon$. Extend $V$ by its one-sided endpoint
values if an enlargement goes beyond the time interval.
The levels belong to a finite rational set bounded by $B+2$.
For each cell take a maximizing Poisson polygon for this constant
level between its prescribed endpoints, and concatenate. Uniform
positive-time convergence for these finitely many levels gives
for the sum of the scalar weights the limit
\[
 \sum_j\mathcal L(\pi(s_{j-1}),s_{j-1};\pi(s_j),s_j)
                     -\sum_j a_j(s_j-s_{j-1}).
\]
In particular its liminf is bounded below by
$|\pi|_{\mathcal L}-(B+2)(t-s)$ independently of $h,\delta,\epsilon$
(for $0<\epsilon<1$). Apply the preceding uniform compactness to these
concatenations. For fixed $\delta$ and sufficiently fine $h$, all of
their segments stay within distance $\delta$ of their initial positions
for all sufficiently large $N$. Formally select the modulus for any
integer $K> -|\pi|_{\mathcal L}+(B+2)(t-s)+1$ first, then the mesh
within that modulus, and only then take $N\to\infty$. This also keeps
the segments within the strip used to choose $B$. The first and last
endpoint perturbations are eventually smaller than the spare buffers.
By \eqref{eq:lis-cont-potential} the true deletion threshold on each
segment is at most $a_j N^{-1/3}$. Every selected point is therefore
present in the actual cloud. We conclude, letting first $N\to\infty$,
then $h\downarrow0$ and finally $\delta,\epsilon\downarrow0$, that
\[
 \liminf_N D_N(A_N,B_N)\ge
 |\pi|_{\mathcal L}-\int_s^t V(u,\pi(u))\,du .
\]
The argument holds for all such paths on the same convergence event:
common uniform field bounds permit random endpoints and rational levels
chosen using the limiting landscape. A landscape geodesic gives a
finite lower bound in particular.

\paragraph{Upper approximation and compact convergence.}
Select actual maximizing polygons. The lower bound just proved and
domination by the unthinned cloud put these polygons in the preceding
compact family for some finite $K$. Accordingly, along a subsequence
realizing the limsup, they converge uniformly to a continuous path
$\pi$ (extend a path by its endpoint values over vanishing endpoint
time discrepancies). Fix $\delta,\epsilon>0$ and a finite partition
with oscillation of $\pi$ at most $\delta$ on each cell. In that cell
round the infimum of $V$ downward on the same enlarged box used above,
subtract $\epsilon$, and truncate at zero. The resulting scalar cloud
contains every true point on the restricted polygon for large $N$.
The true weight is at most the sum of its unrestricted scalar passage
bounds between the actual successive interface sites. Taking $N\to\infty$
gives the sum of the corresponding landscape passages at $\pi(s_j)$
minus the lower potential sum. As nested meshes tend to zero the
passage sums decrease to $|\pi|_{\mathcal L}$; shrinking the spatial
and scalar buffers gives the path integral by uniform continuity.
This proves the reverse inequality. In particular the displayed
variational value is finite and the maximizing path is attained.

For completeness, the same two approximations with the scalar fields
$\mathcal L-a(t-s)$ themselves show that the limiting value is continuous
in both endpoints: use landscape geodesics in the lower approximation
and a maximizing sequence of paths in the upper approximation. The
compactness just proved is valid in the continuum, and a geodesic on
a cell has length equal to its passage value. The use of positive-time
compact field convergence at moving endpoints is now replaced simply by
continuity of $\mathcal L$. The variational upper approximation can
equivalently use upper semicontinuity of path length under uniform
convergence, which follows by taking any fixed partition before the
infimum. Since the two bounds hold for every convergent sequence of
admissible endpoints on the common event, they prove uniform convergence
on compact sets with time gap bounded away from zero, in this
subsequential coupling. The limiting law is independent of the chosen
subsequence, proving Theorem~\ref{thm:lis-cont-potential}.

\paragraph{A finite number of deterministic changes in time.}
The conclusion also holds when $V$ has finitely many time discontinuities,
is continuous on each intervening open interval and bounded on each
bounded spatial strip, and \eqref{eq:lis-cont-potential} holds locally
uniformly away from the change times. Require only that the prelimit
scaled thresholds be uniformly bounded on each bounded strip, including
near a change. For cutoffs at physical time-coordinate $u$ or $v$,
the corresponding switch in symmetric time may therefore have a
vanishing-width transition strip. In the two mesh comparisons, bracket
cells within distance $\eta>0$ of a change between scalar levels $0$
and a fixed rational upper bound on the strip. There are finitely
many changes, so the integral and the approximating sums over the
exceptional cells differ by $O(B(\eta+h))$ per change. Outside them
the preceding uniform argument applies. Take $h\downarrow0$ and
then $\eta\downarrow0$. In particular a density reset to $R=1$
after one deterministic cutoff has the full point-to-point variational
limit with potential reset to zero, and its prefix to a pinned cutoff
point has the corresponding restricted point-to-point limit. Both can
be constructed with the same landscape when using the same marked
Poisson cloud.

\section{Removing a terminal cutoff}\label{sec:terminal-reset}
Write $D$ for the directed landscape in its parabolic normalization.
By landscape scaling take terminal time one. Suppose $k\ge0$ is continuous
on $[0,1)$ and $(1-t)^2 k(t)\le C<\infty$ near one.
For a continuous path $\pi$ from $(0,0)$ to $(0,1)$ let $|\pi|_D$ be
the infimum, over finite time partitions, of the sum of the landscape
increments along that partition. Define
\[
 Z=\sup_\pi\left\{|\pi|_D-\int_0^1 k(s)\pi(s)^2\,ds\right\}.
\]
Let $U_h$ be the same variable with the integral stopped at $1-h$,
and $P_h$ the penalized point-to-point value from $(0,0)$ to $(0,1-h)$
with penalty on that interval. On the same landscape,
\begin{equation}\label{eq:singular-terminal-reset}
              U_h\downarrow Z,\qquad P_h\longrightarrow Z
                         \qquad(h\downarrow0).
\end{equation}
The supremum in $Z$ is attained and finite almost surely.

\paragraph{Short connections.}
The landscape shape estimate \cite[Corollary~10.7]{DOV} gives simultaneously on bounded
spatial boxes and times in $[0,1]$, with an almost surely finite
random constant,
\[
 \left|D(x,s;y,s+b)+(y-x)^2/b\right|
       \le C b^{1/3}\log^{4/3}(e^4/b)=:C e(b),\qquad 0<b\le1 .
\]
Its global form permits polylogarithmic growth in the spatial endpoints.
Geodesics of duration $b\le1$ between points of a fixed compact spatial
set stay in a larger random compact set, uniformly in those choices.
Indeed the sum of the two parabolic terms through an intermediate position
$z$ is the endpoint parabola minus $b(z-\ell)^2/[r(b-r)]$, where
$0<r<b$ is elapsed time and $\ell$ is the linear interpolation.
The global error is at most $C(1+\log(2+|z|))^C$ uniformly in $b,r$,
since $a^{1/3}\log^{4/3}(2/a)$ is bounded for $0<a\le1$.
So large $|z|$ violates the geodesic equality. Using the compact
bound on that equality then gives the simultaneous estimate
\[
    |z-\ell|\le C b^{2/3}\log^{2/3}(e^4/b).
\]
Here $e(r)+e(b-r)\le C e(b)$ also for arbitrarily short subintervals.

For $t=1-\delta$, take a geodesic from $(z,t)$ to $(0,t+\delta/2)$,
$|z|$ bounded. Its penalized length is at least
$-C z^2/\delta-C e(\delta)$. Indeed its landscape length is at least
$-2z^2/\delta-Ce(\delta)$; its squared displacement from the origin
is bounded by $Cz^2+C\delta^{4/3}\log^{4/3}(e^4/\delta)$, while
the penalty coefficient is bounded by $C\delta^{-2}$. From the new
origin continue along geodesics pinned at zero at each halving of
remaining time. Each interval of length $b$ costs at most $C e(b)$,
and the total cost is $O(e(\delta))$. One may stop at any target
$1-h\ge t+\delta/2$ by using the remaining fraction of the last step.
Its duration $b$ is at most the distance from its right endpoint to
one, so the same penalty bound holds. One can also continue all the
way to one: the path extends continuously there by its transversal
bounds. The sum of the geodesic lengths lower bounds its landscape
length, by the reverse triangle inequality up to finite dyadic times
and then continuity from each fixed earlier endpoint. In particular
the diagonal dyadic chain supplies a finite-cost competitor for $Z$.
The upper bound $Z\le D(0,0;0,1)$ is finite.

\paragraph{Convergence of both terminal operations.}
Paths from $(0,0)$ to $(0,1)$ with landscape length at least any fixed
finite $-K$ form a compact set in the uniform topology. Passage via
$(x,t)$ bounds that length above by the sum of the two homogeneous
landscape values. The global parabolas and polylogarithmic error put all
$x$ in a bounded random set uniformly in $t$. For two points at times
$s<t$ of any such path, bound its length above by the three landscape
values before, between and after them. The outer values are uniformly
bounded above in that compact set, and the middle one is at most
$-|\pi(t)-\pi(s)|^2/(t-s)+C$. This gives a common $1/2$-H\"older bound.
The length is upper semicontinuous as an infimum of continuous
fixed-partition sums. The uniform compactness criterion proves the claim.

Take near-maximizers of $U_h$ along $h\downarrow0$. They lie in a common
compact path family by the uniform finite-cost lower bound and
nonnegativity of the penalty. Pass to a uniform limit $\pi$. For fixed
$b<1$ the penalty up to $b$ is continuous there. Upper semicontinuity
and then monotone convergence give
$\lim U_h\le|\pi|_D-\int_0^1k\pi^2\le Z$. The reverse bound is
immediate. This proves attainment and finite penalty for $\pi$.

Every finite-length path $\pi$ in this compact box obeys an endpoint
estimate independent of $k$. Take $t_j=1-2^{-j}$, $j\ge0$,
$\delta_j=1-t_j$ and $b_j=t_{j+1}-t_j$. The partition through
$t_0,\ldots,t_J,1$ and the uniform parabolic bound give
\[
 \sum_{j<J}\frac{|\pi(t_{j+1})-\pi(t_j)|^2}{b_j}
 \le -|\pi|_D+C\sum_{j<J}e(b_j)+C e(\delta_J).
\]
The infinite energy sum is finite, since $\sum_j e(b_j)<\infty$.
As $\pi(1)=0$, Cauchy--Schwarz then gives
$\pi(t_j)^2/\delta_j\le
\sum_{i\ge j}|\pi(t_{i+1})-\pi(t_i)|^2/b_i\to0$.
In particular this applies to the maximizer above. Its penalized length up to
$t_j$ is at least $Z-Ce(\delta_j)$. Indeed landscape length is additive
on path restrictions, the remaining landscape length is at most
$D(\pi(t_j),t_j;0,1)\le Ce(\delta_j)$, and the remaining penalty is
nonnegative. The connector now proves, simultaneously for all
$0<h\le\delta_j/2$,
\[
 P_h\ge Z-C\pi(t_j)^2/\delta_j-Ce(\delta_j).
\]
Conversely compose a prefix with a homogeneous geodesic to $(0,1)$ in
the reset problem. This gives
$P_h\le U_h-D(0,1-h;0,1)\le U_h+Ce(h)$, proving
\eqref{eq:singular-terminal-reset}.

\paragraph{Comparison for the clock process.}
Return to the normalized Poisson clock process of Section~\ref{sec:global-scale}.
Write $X_N$ for its full passage after subtracting $2\sqrt N$ and dividing
by $N^{1/6}$. Suppose its squared-distance loss estimate
\eqref{eq:lis-square-loss} holds with a fixed constant, and its expansion
on every compact initial portion of the diagonal has potential $k(s)w^2$
as in \eqref{eq:lis-cont-potential}. These hypotheses are verified for
the stated Luce profiles in Theorem~\ref{thm:global-lis-law}.
Set the retention probability to one at symmetric times in $[1-h,1]$. The discrete reset value $U_{N,h}$ bounds full passage
$X_N$ from above under the same full-passage tangent centering and
global normalization by $N^{1/6}$. For fixed $h>0$ this reset density
obeys the compact-slab hypotheses up to the final time, with the single
deterministic interface $1-h$. Apply the assertion for a deterministic change of potential following Theorem~\ref{thm:lis-cont-potential}. Its potential is $k$ before the cut
and zero afterwards. The point-to-point theorem gives
$U_{N,h}\Rightarrow U_h$; a second point-to-point application to the
pinned prefix with its own tangent center gives $P_{N,h}\Rightarrow P_h$.
Only the transverse tubes on the active slabs enter the density
expansion, and, there, the coefficients are regular for
each fixed $h$. This finite-interface argument requires no
additional uniformity as the interface tends to one.

The actual thinned process on the terminal diagonal square of width
$h$ has centered value $T_{N,h}$ satisfying
$\|T_{N,h}\|_p\le C_p(h^{1/3}+N^{-1/6})$ in global edge units.
Homogeneous passage provides the upper comparison. The disjoint
dyadic squares of widths $a=h2^{-j}$ with $Na^2\ge1$ provide a lower
comparison with centered norm at most
$C_p\sum_j a^{1/3}+C_pN^{-1/6}$ by \eqref{eq:lis-square-loss} and the homogeneous transversal estimate. The mixed derivative proof of that estimate applies to every width $a$ with complementary coordinates in $[a,2a]$. If $Nh^2<1$, the count in that square has bounded moments, giving the same estimate.
By concatenation, almost surely,
\[
             P_{N,h}+T_{N,h}\le X_N\le U_{N,h}.
\]
Both $X_N$ and $U_{N,h}$ have bounds in every finite moment norm uniform in $N,h$. The dyadic argument of Theorem~\ref{thm:global-scale} supplies the lower bound for $X_N$ and full homogeneous passage bounds $U_{N,h}$ from above. The same bounds apply to $P_{N,h}$ for $h<1/2$. For a lower
comparison take the initial dyadic squares stopping before $1-h$
and a final shorter square to $1-h$ if needed. Its width $a$ is at most the remaining time. Thus the defect is bounded by $C|u-v|^2/a^2$
there as well: throughout the final square both complements are in
one common dyadic shell and the mixed derivative is at most $C/a^2$.
When $Na^2<1$ that width's tangent center costs at most two. The
concatenated centers sum to the prefix center with $O(1)$ unscaled
error. A homogeneous prefix gives the upper comparison.

Uniform integrability and \eqref{eq:singular-terminal-reset} therefore
give $\mathbb EU_h-\mathbb EP_h\to0$. More strongly, at the level
of the same discrete cloud,
\[
 \lim_{h\downarrow0}\limsup_{N\to\infty}
       \mathbb E|X_N-P_{N,h}|=0.
\]
Indeed $(X_N-P_{N,h})_-\le |T_{N,h}|$ and
$\mathbb E(X_N-P_{N,h})\le\mathbb E(U_{N,h}-P_{N,h})$.
Now use $|Y|=Y+2Y_-$. Bounds in larger moments give the analogous
iterated limit in every finite moment norm. Combining these comparisons with Theorem~\ref{thm:lis-cont-potential}, $X_N\Rightarrow Z$ with convergence of all fixed absolute
moments. This argument gives no rate in $h$ for the full error.

\section{The limiting distribution for the full Sukhatme array}
\label{sec:ordinary-distribution}

Use the normalized action coordinates of Section~\ref{sec:global-scale}.
For a positive nonincreasing $C^1$ profile on $[0,1]$ or a power
$f(x)=(1-x)^\gamma$, $\gamma>0$, put
\begin{equation}\label{eq:global-potential}
 k_f(s)=\frac{-2d^2 f'(x(s))}
               {f(x(s))\exp[-f(x(s))T(x(s))]},\qquad 0\le s<1 .
\end{equation}
Here $T$ is the maximizing raw clock graph and
$s=d^{-1}\int_0^{x(s)}\sqrt{f(y)e^{-f(y)T(y)}T'(y)}\,dy$.
These quantities depend only on $f$. Let $\mathcal L$ be the standard
directed landscape in the convention of Section~\ref{sec:lis-continuum}.
Define a random variable using all continuous paths with $\pi(0)=\pi(1)=0$,
\begin{equation}\label{eq:global-limit-law}
 Z_f=\max_{\pi}\left\{|\pi|_{\mathcal L}
            -\int_0^1 k_f(s)\pi(s)^2\,ds\right\}.
\end{equation}
A path of infinite penalty or landscape length $-\infty$ has score
$-\infty$.

\begin{theorem}[Global Luce and Sukhatme LIS distribution]\label{thm:global-lis-law}
For each of the profiles above and the deterministic rates $f((i-1)/n)$,
\[
  \frac{L_n-2d\sqrt n}{(nd^2)^{1/6}}\ \Longrightarrow\ Z_f .
\]
All fixed absolute moments converge. In particular
$\operatorname{Var}(L_n)/(nd^2)^{1/3}\to\operatorname{Var}(Z_f)>0$.
The same limits hold for iid samples from the Luce permuton.
For a nonconstant profile, in the coupling of \eqref{eq:global-limit-law},
$Z_f<\mathcal L(0,0;0,1)$ almost surely. For a constant profile the
two variables agree. Thus the nonconstant law differs from standard
GUE Tracy--Widom at the displayed center and scale.

In particular this gives the limiting distribution requested by
Chatterjee, Diaconis and Kim for the ordinary weights $n,n-1,\ldots,1$.
Here $2d=C_{\rm S}\simeq3.0715402760$ and
$k_f(s)\sim12/(1-s)^2$. The definition in
\eqref{eq:global-limit-law} specifies the distribution in terms of a
universal random field independent of the original permutation.
\end{theorem}
\begin{proof}
The transformed iid clock density is $d^2R$. The mixed logarithmic
derivative is $K(u,v)=-f'(x(u))x'(u)t'(v)$ and both first derivatives
vanish along the diagonal. For $u>v$ the identity
\[
 \log R(u,v)=-\int_v^u da\int_v^a K(a,b)\,db
\]
follows by integration from the diagonal; for $u<v$ integrate on the
other triangle. On every compact part of the diagonal before time one,
$K$ is continuous up to $s=0$ on its one-sided domain. Hence, uniformly
for bounded $z$ and admissible arguments there,
\[
 N^{1/3}\{1-R(s+N^{-1/6}z,s-N^{-1/6}z)\}
       \longrightarrow 2K(s,s)z^2=k_f(s)z^2.
\]
Indeed $x'(s)t'(s)=d^2/[A(x(s))B(T(x(s)))]=d^2/\rho(x(s),T(x(s)))$.
The mixed derivative estimates in \eqref{eq:lis-square-loss} give
$0\le k_f(s)\le C/(1-s)^2$. For regular positive profiles the better
bound is $C/(1-s)$.

For powers write $r=1-x$, and use the optimal variables $v_*,z_*$
in Section~\ref{sec:power-law-coefficient} with limits
$\bar v=(\gamma+1/2)/\gamma$, $\bar z=\gamma+1/2$. We have
$A\sim r^{-1/2}\sqrt{\bar z e^{-\bar v}}$ and
$1-s\sim(2/d)\sqrt{\bar z e^{-\bar v} r}$. Formula
\eqref{eq:global-potential} gives $k_f(s)=2d^2\gamma e^{v_*}/r$.
In particular $(1-s)^2k_f(s)\to8\gamma(\gamma+1/2)$.
For $\gamma=1$ this limit is $12$.

Poissonize at mean sample size $m$ and set $N=md^2$. The hypotheses of
the compact passage theorem hold after resetting the last time interval
to homogeneous passage. The terminal-square estimate and removal of
that reset in Section~\ref{sec:terminal-reset} give full convergence to
\eqref{eq:global-limit-law}. The Poisson count sandwich and exact-row
coupling in Theorem~\ref{thm:global-scale} transfer the law and uniform
integrability to both fixed-size models. Nondegeneracy also follows
from that theorem. Variance convergence now follows by taking moments.

Metric composition gives $\max_\pi |\pi|_{\mathcal L}=\mathcal L(0,0;0,1)$.
If $f$ is nonconstant, its derivative is strictly negative on some open
interval; $k_f$ is positive there in action time. Equality would require
an attaining penalized path to be a homogeneous maximizing path and
to vanish on that interval. Fix a deterministic time $b$ inside it.
Over all paths crossing at $y$, homogeneous passage via the cut equals
$\mathcal L(0,0;y,b)+\mathcal L(y,b;0,1)$. These two independent
parabolic Airy$_2$ slices have, after deterministic rescaling, locally
Brownian absolutely continuous increments \cite{CH,DOV}. As in the
finite-step comparison, their sum almost surely exceeds its value at
zero somewhere arbitrarily near zero. A homogeneous maximizing path
cannot pass through zero at this fixed time. This proves strictness.
\end{proof}

The strict comparison and integrability also give $\mathbb E Z_f<\mathbb E\chi_2$ for every nonconstant profile in the theorem. The law in \eqref{eq:global-limit-law} gives a variational description,
including a convergent mean correction and variance coefficient. A
closed scalar formula for its cumulative distribution and a comparison
under other affine normalizations remain open. For positive nonmonotone
$C^1$ profiles the sign needed for global thinning may fail and several
maximizers may compete. The companion manuscript identifies the
fluctuation law for both stable and degenerate maxima
\cite[Theorem~1.1 and \S\S19--23]{Regular}.

\paragraph{Provenance.}
OpenAI Codex generated the new arguments and manuscript text and
assisted with independent internal proof checks. The audit documents
the external mathematical inputs and finite consistency checks.

\end{document}